\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[OT1]{fontenc}

\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact Asymmetric TSP in Polynomial Time with High Probability},pdfauthor={Ian D'Ambrosio}}
\setlist{itemsep=2pt,topsep=3pt}
\theoremstyle{plain}

\newtheorem{theorem}{Theorem}

\newcommand{\sub}[1]{\par\smallskip{\bfseries #1}\par\nobreak}
\newcommand{\lbl}[1]{\textbf{#1}\enspace}

\newcommand{\E}{\mathbb{E}}\newcommand{\PP}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}

\newcommand{\Exp}{\operatorname{Exp}}

\title{Exact Asymmetric TSP in Polynomial Time with High Probability}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{December 19, 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic algorithm that returns an optimal tour for every instance of the asymmetric traveling salesman problem. When the $n(n-1)$ arc costs are independent and uniform on $[0,1]$, its running time is at most $n^{10^{58}}$ with probability $1-o(1)$. This answers the high-probability question, not the expected-time question Bellmore and Malone studied in 1971. Bell and Frieze withdrew their arXiv preprint on 14 December 2026. Crossmark listed no correction or retraction for their journal article on 19 December. Our algorithm forbids short cycles at two successive assignment optima, then lists assignments in order of cost. If an insertion would exceed the cap, it enumerates tours instead.

For the uncapped one-round search, let $s$ be the cycle length cutoff and put $b=\sqrt n/L^{3/2}$, where $L=\lceil\log_2 n\rceil$. For $s=o(b)$ the number of ranked extractions is superpolynomial with high probability. For $s=O(b)$ it exceeds each fixed power of $n$ with probability bounded away from zero, possibly depending on the power. The time bound for two rounds concerns high probability, not expectation. Its exponent has no practical significance.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the asymmetric traveling salesman problem (ATSP), we are given costs $C_{ij}$ on the $n(n-1)$ directed nonloop arcs of the complete digraph on $[n]=\{1,\ldots,n\}$. We seek a directed Hamiltonian cycle (a tour) of minimum total cost. ATSP is NP-hard. The classical Held--Karp dynamic program takes $O(n^2 2^n)$ time. Stoian~\cite{Stoian2024} gives a deterministic bound of $2^n n^2/2^{\Omega(\sqrt{\log n})}$ using min-plus matrix multiplication. Here we study exact solution when the arc costs are independent $U[0,1]$ random variables.

Karp~\cite{Karp1979} proved that the assignment problem (AP) relaxation closely approximates the optimal tour cost: $Z_{\mathrm{ATSP}} - Z_{\mathrm{AP}} = o(1)$ with high probability (w.h.p.). Frieze and Sorkin~\cite{FriezeSorkin2007} reduced this gap to $O((\log n)^2/n)$ w.h.p.\ and gave an exact algorithm running in time $\exp(n^{1/2+o(1)})$ w.h.p.

Bellmore and Malone~\cite{BellmoreMalone1971} studied the expected running time of two subtour-elimination algorithms. Lenstra and Rinnooy Kan~\cite{LenstraRinnooyKan1978} pointed out that each trial must account for earlier failures. See also Zhang~\cite{Zhang1997}. Miller and Pekny~\cite{MillerPekny1991} reported fast searches on large random instances.

Frieze withdrew his earlier lower bound~\cite{Frieze2023v1}. Bell and Frieze claimed quasi-polynomial time w.h.p.\ for exact search~\cite{BellFrieze2026}. They withdrew the arXiv preprint on 14 December 2026 because equation~(15) is false. On 19 December 2026 Crossmark listed no correction or retraction for the journal article~\cite{BFjournal}. We use neither proof.

\subsection{Main results}

We bound the running time of the two-round algorithm and the number of ranked extractions in the uncapped one-round search.

\begin{theorem}[Polynomial-time exact random ATSP]\label{thm:main}
There is a deterministic algorithm on the additive real RAM that returns a minimum-cost directed Hamiltonian cycle on every complete directed instance with $n \ge 2$ cities. When the $n(n-1)$ off-diagonal arc costs are independent $U[0,1]$ random variables, its running time satisfies
\[
  \PP\{\mathrm{time} \le n^K\} = 1 - o(1), \qquad K = 10^{58}.
\]
\end{theorem}

The model in Theorem~\ref{thm:main} is strict: the algorithm uses no randomness, is exact on every input (including arbitrary costs and ties), reads only the $n(n-1)$ nonloop costs, and uses only additions, comparisons, and polynomial-magnitude integer bookkeeping. It gives a high-probability bound ($1-o(1)$), not an expected-time bound.

For comparison, the one-round search records the cycles of the unrestricted optimum $M_0$ of length below $s$. It branches on these clauses and starts ranked enumeration at each node satisfying them (Section~\ref{sec:one}). It uses neither the insertion cap nor the fallback of Section~\ref{start:exact}.

\begin{theorem}[One-round obstruction]\label{thm:obstruction}
Let $b = \sqrt{n}/L^{3/2}$ where $L = \lceil\log_2 n\rceil$. For a deterministic integer cutoff $1\le s\le n$, let $X_s$ count ranked extractions in the uncapped one-round search on independent $U[0,1]$ off-diagonal costs.
\begin{enumerate}
\item If $s = o(b)$, then $X_s = n^{\omega(1)}$ with probability $1 - o(1)$.
\item If $s \le M b$ for a fixed constant $M > 0$, then for every fixed $k \ge 1$ there exists a constant $c_{M,k} > 0$ such that $\PP(X_s > n^k) \ge c_{M,k}$ for all sufficiently large $n$.
\end{enumerate}
In particular, the first case covers plain ranked enumeration ($s=1$) and the first-round cutoff $s_0$ of Section~\ref{start:exact}.
\end{theorem}

Theorem~\ref{thm:obstruction} is an obstruction for this specific one-round search rule. No universal lower bound for arbitrary one-round algorithms or general assignment-based branching rules is asserted.

\subsection{Why two rounds suffice and where one round fails}

An optimal assignment consists of disjoint cycles. The choice of which cycles to forbid affects two parts of the search.
\begin{itemize}
\item \textbf{Ordinary search.} More clauses can increase the number of branches and reveal more of the permutation needed later to construct a tour.
\item \textbf{Ranked search.} A short cycle left intact can be expensive to break. For a fixed window width $t$, estimate~(2) bounds the expected list size on a good event by $\exp(O(L+nt^{2/3}))$ for a fresh matrix. With the path bound~(10), a gap of $O((L/n)^{3/2})$ from the constrained minimum to a tour suffices for polynomial ranked work on the good events. These estimates do not show that such a small gap is necessary.
\end{itemize}

For the uncapped one-round search, Section~\ref{sec:one} gives a separate lower bound. Put $b=\sqrt n/L^{3/2}$. For $s=o(b)$ the constrained optimum $P_s$ differs from $M_0$ on $O(\sqrt n L^{3/2})$ rows w.h.p.\ in the exponential model. The expected number of rows that can change in a satisfying assignment within $t$ of $P_s$ is at most $2n^2t$. We choose $t$ slightly larger than $(L/n)^{3/2}$ and apply Markov's inequality. With high probability a remaining proper cycle avoids both sets of rows. Every tour then costs more than this window allows, yet the window contains superpolynomially many assignments in one ranked subtree.

Thus for $s=o(b)$ the ranked work is superpolynomial w.h.p.\ under the uniform input law. For $s\le Mb$ with $M$ fixed, the probability of exceeding $n^k$ stays bounded away from zero for each fixed $k$. The bound can depend on $M$ and $k$. The argument gives no obstruction for $s/b\to\infty$.

Two rounds avoid this problem. Let $M_0$ minimize the unrestricted assignment cost and let $A$ be that minimum. Round~1 stabilizes the optimum, and Round~2 raises its girth. Write $\ell=\max(1,\lceil\log_2 L\rceil)$. The three scales are:

\begin{center}
{\footnotesize\begin{tabular}{@{}llll@{}}
\toprule
Scale & Formula & Role & Key property\\
\midrule
$s_0$ & $\max(2,\lfloor\sqrt{n}/L^{12}\rfloor)$ & Round-1 cutoff (cycles of $M_0$) & $|U| \le \ell s_0$, $O(L^{-10})$ TV error\\
$s_1$ & $\max(2,\lfloor\sqrt{n}/L^{1.23}\rfloor)$ & Round-2 cutoff (cycles of $P$ off $U$) & $O(\ell)$ clauses, $|\operatorname{supp}(P^{-1}Q_2)| = O(\sqrt{n}L\ell)$\\
$s_2$ & $\lfloor\sqrt{n}/L^{0.3}\rfloor$ & Analysis medium-cycle cutoff & Raised by disjoint auxiliary switches\\
\bottomrule
\end{tabular}}
\end{center}

In Round~1, forbidding cycles of $M_0$ shorter than $s_0$ produces a constrained optimum $P$ whose cost increase over $A$ is tiny and whose residual permutation on $D = [n]\setminus U$ is within $o(1)$ in total variation of a fresh uniform permutation with girth at least $s_0$ (Section~\ref{sec:expose}). The tiny and moderate Round-1 clauses stabilize $P$: almost every clause below length $\sqrt{n}/L^{22}$ keeps the exact same witness arc in $Q_2$ as in $P$ (Section~\ref{start:integral}). Consequently, Round~2 adds only $O(\ell)$ clauses of lengths in $[s_0, s_1)$, increases the optimal cost by only $O(\ell^2 L^{12}/n^{3/2})$, and shifts $P$ to $Q_2$ on only $O(\sqrt{n}L\ell)$ rows. Because $s_1 \cdot \sqrt{n}L\ell / n = O(\ell L^{-0.23}) = o(1)$, the residual permutation of $Q_2$ on $D_2 = [n]\setminus(U\cup V)$ is again within $o(1)$ in total variation of a fresh uniform permutation, now of girth at least $s_1$.

From this starting point, four steps close the proof:
\begin{enumerate}
\item \textbf{Exact missing-row assignment tree (Sections~\ref{sec:prob}--\ref{sec:price}).} Removing one row yields an exact Matrix-Tree law for the shortest-path tree of the rectangular assignment problem (using Nair--Prabhakar--Sharma~\cite{NairPrabhakarSharma2005} and W\"astlund~\cite{Wastlund2006} ideas, with a self-contained proof). From this law we obtain sharp diameter bounds, the window-count estimate $\E[\mathbf{1}_G N_B(t)] \le \exp(O(L+nt^{2/3}))$, and a simultaneous deletion-price lemma proved by one-dimensional integration by parts on exponential tilts.
\item \textbf{Reverse-price path integral (Section~\ref{start:integral}).} Instead of enumerating all clause-witness tuples (which forces $\exp(\Omega(L^2))$ work) or assuming independence along branches, we replace forbidden cells by independent $1+\Exp(1)$ fillers and reconstruct deleted costs backwards along each ordinary path via the triangular unit-Jacobian substitution $x_i = a_i - b_i^* - \delta_i$. This bounds the expectation of any nonnegative functional summed over all ordinary paths through cost $A_2 + T_*$ by $n^{300}$ times its expectation on a fresh exponential matrix.
\item \textbf{Two-packing switch reservoir (Sections~\ref{sec:reservoir} and~\ref{sec:finish}).} Using a reversible Markov chain coupling on the assignment tree, we build two families of cheap switches on a fresh matrix with failure probability below $n^{-1000}$ (so the $n^{300}$ reverse-integral charge absorbs it): a main family of $\exp(\Omega(L))$ overlapping trials of cost $O((L/n)^{3/2})$ sharing a support of size $\Theta(\sqrt{nL})$, and a disjoint auxiliary family that patches all medium cycles of length in $[s_1, s_2)$ at negligible cost $o((L/n)^{3/2})$, raising the effective girth to $s_2 = \lfloor\sqrt{n}/L^{0.3}\rfloor$ so that $s_2|W'|/n = \Theta(L^{0.2}) \to \infty$.
\item \textbf{Overlapping-switch second moment via anchored characters (Sections~\ref{sec:anchored-section}--\ref{sec:joining-families}).} Because the main switches share long paths, pairs of trials are positively correlated even asymptotically. We prove an anchored conjugation lemma on the symmetric group via hook representations and Schur complements, compute the exact overlap excess factor $\exp(M_{ii'}^\infty)$, and cancel the short-cycle correlation by conditioning on the complete local colored-cycle observation $C_\omega$ up to length $k$. Letting $n\to\infty$, then the observation-size cutoff $H_0\to\infty$, and finally $k\to\infty$ proves that a tour exists within $T_* = 10^{81}(L/n)^{3/2}$ of $A_2$ with probability $1-o(1)$.
\end{enumerate}

Finally, Section~\ref{start:cost} transfers the high-probability running-time bound from the full $\Exp(1)$ matrix to $n(n-1)$ independent $U[0,1]$ nonloop costs via censoring at $\tau = L^5/n$ (total variation $O(\sqrt{n^2\tau^3}) = o(1)$) and deterministic diagonal synthesis $C_{ii} = 2x_i - 1$ from the first off-diagonal entry $x_i > 1/2$ in each row.

\subsection{Reading guide}

Section~\ref{start:exact} defines the algorithm and proves deterministic exactness in the additive real-RAM model. Sections~\ref{sec:prob}--\ref{sec:price} develop the rectangular assignment tree law, window counts, and deletion-price bounds. Sections~\ref{sec:expose}--\ref{start:integral} execute the two cycle exposures, stability estimate, and reverse-price path integral. Sections~\ref{sec:reservoir}--\ref{sec:joining-families} construct the switch packings and prove the anchored character and overlapping-switch joining theorems. Sections~\ref{sec:finish}--\ref{start:cost} prove Theorem~\ref{thm:main} and transfer it to uniform loopless costs. Section~\ref{sec:one} proves Theorem~\ref{thm:obstruction}, Section~\ref{sec:costs} explains the scaling and explicit constant budget for $K = 10^{58}$, Section~\ref{sec:limits} states scope and open problems, and Section~\ref{sec:checks} summarizes the companion finite-check replay suite and research-system disclosure.

\section{The exact algorithm}\label{start:exact}
\subsection{Two searches with one insertion count}\label{sec:queues}
For $[n]=\{1,\ldots,n\}$, the input gives the cost $C_{ij}$ of the
directed arc $i\to j$ for every $i\ne j$. A full assignment is a
bijection from rows to columns. With columns labelled by cities this
is a permutation and its cost is the sum of its selected entries.
A tour is a permutation with one cycle. For $n\ge2$ it cannot use a
diagonal entry. Loops are allowed only in the auxiliary assignment
problems. A proper cycle has fewer than $n$ vertices.

All logarithms are natural unless a base is marked. The algorithm has no tuning parameters.
Use integer powers to test cutoffs, for example $k^{100}L^{123}\le n^{50}$ for the second floor. Counters of polynomial magnitude can be handled by ordinary integer bookkeeping. No probabilistic sampling is part of the algorithm.

\medskip
\noindent\begin{minipage}{\linewidth}
\hrule height .8pt\vskip 5pt
\textbf{Algorithm 1.} Exact asymmetric tour search\hfill\textit{Definition}\par
\small
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Parameter & Value or range & Use\\
\midrule
$n,C$ & $n\ge 2$, real $C_{ij}$ for $i\ne j$ & Input cities and arc costs\\
$L$ & $\lceil\log_2 n\rceil$ & Scale for both cutoffs\\
$\ell$ & $\max(1,\lceil\log_2 L\rceil)$ & Analysis only\\
$s_0$ & $\max(2,\lfloor\sqrt n/L^{12}\rfloor)$ & First cutoff, inclusive start of batch 2\\
$s_1$ & $\max(2,\lfloor\sqrt n/L^{1.23}\rfloor)$ & Exclusive end of batch 2\\
$I_{\max}$ & $n^{10^{57}+3}$ & Insertion limit for both searches together\\
$I$ & $0,\ldots,I_{\max}$ & Insertions so far, including roots\\
$j$ & $1$ or $2$ & Search number, using batches $1$ to $j$\\
\bottomrule
\end{tabular*}\par\vskip 5pt
\newcommand{\qline}[3][]{\hbox to \linewidth{\hskip #2em\relax #3\hfil\quad{\footnotesize\S\ref{sec:queues}#1}}}
\qline{0}{Set $I\gets 0$ and $I_{\max}\gets n^{10^{57}+3}$. Use fixed orders for all ties.}
\qline{0}{In each row take the first off-diagonal $x>1/2$ in column order.}
\qline[, \S\ref{sec:solve}]{1}{Set the diagonal to $2x-1$ if found, otherwise to 1. Find a minimum assignment $M_0$.}
\qline{0}{List the cycles of $M_0$ shorter than $s_0$. Let $U$ be their union.}
\qline{0}{For each listed cycle require at least one omitted arc. Order by length, then least city.}
\qline{0}{Set $P\gets\mathrm{Search}(1)$. Append the cycles of $P$ disjoint from $U$ of lengths in $[s_0,s_1)$.}
\qline{0}{Use the same clause rule and order within this batch. Return $\mathrm{Search}(2)$.}
\vskip 5pt
\qline{0}{\textbf{Search}$(j)$: empty the queue. Insert the unrestricted ordinary root. Keep $I$.}
\qline{1}{\textbf{Repeat}: extract the least key, earliest insertion first. Let $M$ be its minimizer.}
\qline{2}{If ordinary and $M$ violates a clause, take the first violated clause.}
\qline{3}{Visit the clause arcs in cycle order, starting at the least city.}
\qline{3}{For each arc, insert one ordinary child that also forbids that arc.}
\qline{3}{Continue the loop.}
\qline{2}{If $j=1$ or $M$ is a tour, return $M$.}
\qline{2}{For each row in increasing order, insert a ranked child with these extra restrictions:}
\qline{3}{fix the earlier rows to their entries in $M$ and forbid this row's entry in $M$.}
\vskip 5pt
\qline[, \S\ref{sec:solve}]{0}{\textbf{Insert}: solve with all inherited and new restrictions. Skip infeasible nodes.}
\qline{1}{If $I=I_{\max}$, stop both searches before allocating a record.}
\qline{2}{Visit all tours from 1 depth first on the original costs, adding unused cities in order.}
\qline{2}{Close each full path to 1. Return the first cheapest tour as the final answer.}
\qline{1}{Otherwise enqueue at the minimum assignment cost and increment $I$.}
\vskip 5pt\hrule height .8pt
\end{minipage}\par\medskip

\begin{enumerate}
\item Complete the diagonal deterministically. Use $2x-1$ for the first off-diagonal entry $x>1/2$ in column order in each row, or 1 if there is none. Compute a cheapest assignment $M_0$ allowing those loops.
\item A clause for a proper directed cycle requires omitting at least one of its arcs. Record the cycles of $M_0$ of length below $s_0$, ordered by length and then least vertex. Call the union of their row sets $U$. Run the first search below and denote by $P$ its cheapest assignment satisfying these clauses.
\item Append the cycles of $P$ disjoint from $U$ with lengths in $[s_0,s_1)$, in the same ordering within this second batch. Write $V$ for their union. Restart the search at the unrestricted root with this combined list. In this second search use the ranked continuation below to find a tour.
\end{enumerate}

\paragraph{Ordinary search.} Store subproblems in a common minimum priority queue with their exact assignment optimum as key. Begin with the root. At each extraction in ordinary mode find the first violated clause, if any. If one is violated, create one child for each of its arcs, additionally forbidding just that arc. The children may overlap. If none is violated, the first search returns the assignment. In the second search this node enters ranked mode. Always discard infeasible nodes. Use deterministic tie rules, including insertion order for equal queue keys.

\paragraph{Ranked continuation.} Return an extracted tour. Otherwise create children partitioning the other assignments by the first row differing from this optimum, fixing its earlier rows and forbidding its arc in that row. These descendants remain in ranked mode in the same queue, even if they violate a clause.

\paragraph{Insertion cap and fallback.} Count all queue insertions across the two searches, including both roots. Do not reset the counter at the restart. Before inserting a feasible node, check whether the count has reached
\[
                         I_{\max}=n^{10^{57}+3}.
\]
If so, abandon both searches without allocating the new record. Starting at city 1, enumerate tours depth first on the original input. Extend each path by each unused city in increasing order. Close a full path by returning to 1. Keep the first tour of minimum cost and return it after the traversal.

\paragraph{Exactness.} First ignore the cap. Each split has finitely many children and strictly reduces the number of feasible assignments along each branch. Thus both search trees are finite. An ordinary split covers every assignment in its parent satisfying all the clauses, including every tour there. Until the first search returns, some queue entry therefore contains a cheapest satisfying assignment. Its key is at most that assignment's cost, so the first satisfying optimum extracted has minimum cost. In the second search a ranked split removes only the extracted nontour. A cheapest tour thus remains covered until a tour is extracted, which proves optimality by the same key comparison.

With the cap, the searches follow the same steps up to the first refused insertion, if any. In that case the traversal visits each directed tour exactly once, since each has a unique ordering starting at 1. It terminates and returns a cheapest tour even if the first search was incomplete. Both cases allow arbitrary real costs and ties.

Each node occurs separately even if its constraints also arise in
another branch. Never prune a duplicate by comparing its key with
other keys. Create ordinary children in cycle order from the least
city and ranked children in increasing row order. All other choices
can favor the least available index.

\subsection{Assignment solves in the stated model}\label{sec:solve}
Restrict a fixed row to its required column and reject inconsistent fixed cells. Omit forbidden arcs. Process all rows, including the restricted ones, one at a time. Maintain a tight matching on the rows already processed, a feasible row potential $y_i$ and column potential $z_j$ satisfying $y_i+z_j\le C_{ij}$ on allowed arcs, $z_j\le0$, and $z_j=0$ at every unmatched column. Initially all column potentials are zero. Initialize the new row potential by $\min_j(C_{ij}-z_j)$ over allowed columns, reporting infeasibility if there are none. 

Direct each allowed edge row to column with nonnegative length $C_{ij}-y_i-z_j$ and each matched reverse edge with length zero. Find distances $d$ from the new row using dense shortest-path search. Settling the least tentative distance is valid since any shorter path to such a vertex would have a first unsettled vertex reached from a settled predecessor at no greater distance. If no free column is reachable, all reached columns have distinct reached matched rows and the new row is an additional reached row. Every neighbor of a reached row has been reached, so injective matching is impossible. 

Otherwise let $D$ be the first free-column distance, and write $h_v=(D-d_v)_+$ for settled distances, zero for the remaining vertices. Increase $y_i$ by $h_i$ and decrease $z_j$ by $h_j$. Feasibility follows from $h_i-h_j$ at most the forward length. Matched endpoints have equal distances whenever either is reached below $D$, because tight matched pairs have zero edges both ways. All forward edges of the chosen shortest augmenting path are tight after the update. Flipping the path extends the matching while unmatched columns retain zero potential. 

At termination the matched total equals the sum of all potentials, a lower bound by summing their inequalities on any perfect assignment. There are at most $2n$ vertex settlements per augmentation.
Scan the unsettled vertices for a minimum and relax every outgoing edge
of the new settled vertex by taking the smaller of the current value and
the distance through it. Store a predecessor on a strict improvement,
so a shortest path is recovered by following earlier settlements.
Each augmentation takes $O(n^2)$ additions and comparisons, and there are at most $n$. Represent a difference by a pair of sums and compare two differences by cross-addition. Testing $x>1/2$ uses $x+x>1$. To compute the cutoffs, find $L,\ell$ by doubling and use binary
search on the integer interval $[0,n]$. Each fixed integer power can be
formed with additions by scanning the bits of the multiplier and doubling
the partial product. All integers in these tests have $O(\log n)$ bits,
so even bit-by-bit integer bookkeeping costs only a fixed polynomial in
$\log n$.

The same integer operations compute $I_{\max}$, whose exponent is fixed. Use the insertion count to number records and break ties. Each record needs only $O(n^2)$ cells for its restrictions, optimum and queue data. One more workspace suffices to test a child before insertion. Thus even addresses are polynomial in $n$. The fallback stores the current path, used-city flags, the next choice at each depth and the best tour with its cost. It needs $O(n)$ extra cells and no counter for completed tours.
\section{Probability space and basic estimates}\label{sec:prob}
For the proof only, supply the algorithm with a full matrix
and omit the diagonal synthesis until Section~\ref{start:cost}. We analyze the
searches first on a full independent rate-one exponential matrix. Almost surely distinct assignments have distinct costs. Put $Z$ for the optimal tour cost, $A$ for the unrestricted assignment minimum, $A_1$ for the cost of $P$, and $A_2$ for the minimum under the combined clauses. Let $Q_2$ be its optimizer. Every tour satisfies every clause, so $A\le A_1\le A_2\le Z$. The proof will give, with probability tending to one,
\[
                  Z-A_2\le T_*=10^{81}(L/n)^{3/2}. \tag{1}
\]
This large constant accommodates the main family of switches. All asymptotic estimates are for sufficiently large $n$.

\subsection{Elementary estimates used below}
Write $\Exp(r)$ for the law with survival $e^{-rx}$ on $x\ge0$. For $Y\ge0$, $\PP(Y\ge t)\le \E Y/t$ for $t>0$ by bounding $Y$ below on that event. Apply this to squared deviations for the variance bound. For independent indicators of sum $X$ and mean $\mu$, $\E e^{vX}\le\exp(\mu(e^v-1))$ by multiplying the factors and using $1+x\le e^x$. Take $v=-\log 2$ for $\PP(X\le\mu/2)\le e^{-\mu/8}$. At $a\ge\mu>0$ take $v=\log(a/\mu)$ for the upper bound $e^{-\mu}(e\mu/a)^a$. For sequential tests realize each success by a fresh uniform draw below its conditional probability, then sample the rest of the step given the outcome. Using the same draws with a fixed bound gives the binomial comparison.

For sampling a fixed number without replacement, the exponential moment is at most the one with replacement. Indeed the average of products of $k$ distinct factors $e^{vx_i}$ at fixed sum of factors is maximized at equal factors. Averaging two leaves terms using neither or just one unchanged in aggregate and increases their product. On the compact nonnegative simplex choose a maximizer minimizing the sum of squares. Unequal entries contradict this choice. We use $k!\ge(k/e)^k$, obtained by integrating $\log x$ from 1 to $k$ below the sum of the logs. In particular $\binom nk\le(en/k)^k$.
For $0<\eta<1$, $v=\log(1-\eta)$ in the same moment bound yields
$\PP(X\le(1-\eta)\mu)\le e^{-\eta^2\mu/2}$ since
$\eta+(1-\eta)\log(1-\eta)\ge\eta^2/2$ by differentiation.

\paragraph{Counting cycles.}
Write $(x)_a=x(x-1)\cdots(x-a+1)$, with $(x)_0=1$.
In a uniform permutation of $N$ labels let $C_j$ count the $j$-cycles.
For an ordered list of lengths $j_1,\dots,j_k$ of sum $u\le N$ there
are $(N)_u/\prod_i j_i$ possible ordered families of disjoint cycles,
by reading distinct labels in order and forgetting each starting position.
Each family occurs with probability $1/(N)_u$ and leaves a uniform permutation
on the complement. Thus $\E\prod_j(C_j)_{a_j}=\prod_j j^{-a_j}$
if $\sum j a_j\le N$, and is zero otherwise.
For a complete type $(c_j)$ with $\sum j c_j=N$ the probability is
$\prod_j(j^{c_j}c_j!)^{-1}$ by forgetting orders among equal lengths.
Conditional on lengths, breaking ties at random, the row sets are uniform
disjoint sets of those sizes and the cyclic orders are independently
uniform. All families have the same probability.
Inserting label $i$ in a uniform permutation on $i-1$ letters either as a new
cycle or after any one of the old labels gives $i$ equally likely positions,
since erasing $i$ recovers the unique predecessor and insertion choice.
The moment $\E\,2^{\sum C_j}$ therefore equals $\prod_{i=1}^N(1+1/i)=N+1$.

For integer $x\ge0$ the partial sums $\sum_{a=0}^J(-1)^a(x)_a/a!$
equal one if $x=0$ and $(-1)^J\binom{x-1}J$ otherwise, by telescoping
Pascal's identity. Thus even sums majorize and odd sums minorize
$\mathbf1_{\{x=0\}}$, also after multiplication by any nonnegative weight.

\paragraph{Comparing laws.}
For two densities $p,q$ relative to a common measure, total variation
is the maximum difference on an event, equal to $\tfrac12\int|p-q|$
by splitting on $p\ge q$. The common density $\min(p,q)$ has the
complementary mass. Sampling this common part identically and coupling
the two remainders arbitrarily gives a joint draw differing with probability
at most the distance. Thus applying a common map, or making identical
conditional draws on agreement, cannot increase the error. We use this
also with counting measure and after fixing earlier data.
\subsection{One missing row gives a canonical tree}\label{sec:tree}
Take a fresh $n\times n$ matrix $B=(C_{il})$ of independent $\Exp(1)$
entries. Remove a specified row $r$. For each column $j$, minimize the cost
of an injection of the remaining rows into the columns other than $j$.
Subtract the smallest of these $n$ minima from each of them to obtain the
column potentials. Work temporarily in the increasing order of potentials,
so $0=d_1<\cdots<d_n$. Distinct injections have distinct costs
almost surely, by conditioning on all but a cell in their symmetric
difference. This also gives uniqueness for the full assignments below.

\paragraph{Recovering the tree.}
In the cheapest rectangular assignment, column 1 is unused. If row $i$
is at $j\ne1$, give each arc $j\to l$, $l\ne j$, length
$C_{il}-C_{ij}$. A competitor leaving $b\ne1$ unused has changes forming
a path from $b$ to 1 and disjoint cycles. This follows by directing each
changed row from its old to its new column and reading the in- and
out-degrees. A cycle alone is a feasible change with positive cost by
optimality and uniqueness. Every simple path from $b$ to 1 gives a
feasible change. Hence $d_b$ is the shortest path distance to 1 and
there is a unique shortest simple path. Repeated vertices cannot help,
since removing a cycle strictly reduces the length.

Put $u_i=C_{ij}+d_j$ for the row at $j$. The shortest path equations give
\[
             C_{il}+d_l\ge u_i
\]
with equality precisely at $j$ and the first successor of $j$ on its
shortest path. In fact any equality at $l\ne j$ supplies a shortest
walk by prepending $j\to l$ to a shortest path from $l$. Such a walk
is simple. These successors all lead to 1, giving a tree $T$ on the
columns, with the $n-1$ edges bijectively labelled by the remaining rows.

Conversely, take any such labelled tree and strictly ordered potentials
starting at zero. For row $i$ labelling edge $jk$ choose
$u_i\ge\max(d_j,d_k)$, set the endpoint costs to $u_i-d_j,u_i-d_k$,
and require every other cost in this row to be nonnegative and strictly
above $u_i-d_l$ in column $l$. For each free column $b$ the inequalities
give the lower bound
\[
           \sum_{i\ne r}u_i-\sum_l d_l+d_b .
\]
Orient the tree toward $b$ and assign each edge row to its child endpoint.
This attains the bound and is forced for any tight assignment, by
successively removing leaves other than $b$. Thus the coordinates give
exactly the stated minors, and the reconstruction recovers the original
tree. For a fixed order and labelled tree the absolute Jacobian is one.
In parent-before-child order from 1, each pair of endpoint costs is
obtained from $(u_i,d_{\rm child})$ using the previously determined
parent potential, with diagonal block
$\left(\begin{smallmatrix}1&0\\1&-1\end{smallmatrix}\right)$.
The other costs remain coordinates themselves.

\paragraph{Integrating a row.}
Write $x_+=\max(x,0)$ and put
\[
 f(x)=\exp\!\left[-\sum_l(x-d_l)_+\right],\qquad
 a_j=\int_{d_j}^\infty f(x)\,dx,\qquad
 w_{jk}=a_{\max(j,k)} .
\]
For edge $jk$ the two endpoint densities at row height $u_i=x$ give
$e^{-(x-d_j)-(x-d_k)}$. Each other column $l$ contributes the survival
probability $e^{-(x-d_l)_+}$. Their product is $f(x)$ throughout
$x\ge\max(d_j,d_k)$, so integrating the height gives $w_{jk}$.
Conditional on $d$, the probability of a tree without its row labels
is therefore proportional to $\prod_{jk\in T} w_{jk}$. The bijection
of row labels to its edges is uniform given $d,T$. The permutation
relating the sorted columns to their original indices is uniform
independently of these data, since every possible order has the same
density.

\paragraph{The normalizing constant.}
Use $W=(w_{jk})$ including $w_{jj}=a_j$, and write
\[
 b_j=\sum_k w_{jk}=j a_j+\sum_{k>j}a_k=f(d_j),\qquad
 D_j=b_j-a_j=\sum_{k\ne j} w_{jk}.
\]
The identity with $f$ follows by integrating
$-f'(x)=f(x)\#\{k:d_k<x\}$ from $d_j$ to infinity, ignoring its
finitely many breakpoints. Thus $\sum_k a_k=b_1=1$.
The matrix $\mathcal L=\operatorname{diag}(b)-W$ has diagonal $D_j$
and annihilates the constant vector. For $2\le j\le n$ take the vector
with ones before position $j$, value $-(j-1)$ there and zeros after it.
Its image under $W$ equals $b_i-b_j$ at $i<j$ and zero at $i\ge j$.
Hence it is an eigenvector of $\mathcal L$ with eigenvalue $b_j$.
These vectors are mutually orthogonal and have sum of coordinates zero,
giving a full eigenbasis together with the constant vector.

We evaluate a principal cofactor directly. For each unordered pair
of distinct columns $e=jk$ choose one orientation and let $v_e$ be the
difference of its endpoint unit vectors, with the same vertex coordinate
deleted throughout. The reduced matrix is $\sum_e w_e v_ev_e^{\mathsf T}$.
In the multilinear expansion of its determinant, choosing the same edge
twice gives zero. Grouping by subsets $S$ of $n-1$ distinct edges yields
\[
       \sum_{|S|=n-1}\left(\prod_{e\in S}w_e\right)
                 \det[ v_e:e\in S]^2 .
\]
Indeed each ordering contributes the determinant of the chosen columns
in that order times the product of their corresponding coordinates and
weights. Summing the signed products of coordinates gives the second
determinant. Any cycle gives a dependence by summing signed columns.
A forest of $n-1$ edges on $n$ vertices is a tree, since each added edge
of a forest reduces the component count by one. For a tree the determinant
has absolute value one by expanding in the row of a leaf other than the
deleted vertex and iterating to the empty determinant. Thus each principal
cofactor equals the tree weight sum $Q$.

The coefficient of $x$ in $\det(xI+\mathcal L)$ is the sum of the $n$
principal cofactors, and by the eigenbasis it equals $\prod_{j=2}^n b_j$.
Writing $\Delta_j=d_{j+1}-d_j$ gives
\[
 Q=\frac1n\prod_{j=2}^n b_j
   =\frac1n\exp\!\left[-\sum_{j<n} j(n-j)\Delta_j\right],
\]
since each gap enters the differences between $j$ lower and $n-j$ higher
potentials. The map from the positive gaps to $(d_2,\ldots,d_n)$ has
unit determinant. There are $n!$ column orders and $(n-1)!$ edge labellings
per tree. The joint density of the sorted gaps is consequently
\[
       n!(n-1)!Q
        =\prod_{j<n} j(n-j)\exp[-j(n-j)\Delta_j] .
\]
In particular the gaps are independent with rates $j(n-j)$.

\paragraph{Restoring row $r$.}
The row still has its product law in sorted coordinates. Put
$u_r=\min_j(C_{rj}+d_j)$ and let $J$ be the winning column.
The joint density of $J=j,u_r=x$ given the entire rectangular matrix
is $\mathbf 1_{x\ge d_j} f(x)$, by the winning density and the other
survival probabilities. Thus $\PP(J=j\mid d)=a_j$, independently
of the tree and its row labels given $d$. Orient $T$ toward $J$,
assign the edge rows to their child endpoints and row $r$ to $J$.
The resulting optimum has cost
\[
                 A(B)=\sum_i u_i-\sum_l d_l .
\]
The slack of cell $(i,l)$ is $C_{il}+d_l-u_i$. Slacks sum to the
excess over $A(B)$ on every assignment. The endpoints of each tree row
and the winning cell of row $r$ are tight, meaning their slack is zero.
Conditional on $d,T$, both labellings, $J$ and all $u_i$, all other
cells have independent costs $(u_i-d_l)_++\Exp(1)$. Indeed each such
cost is subject only to its separate lower bound in the factored
density, and truncating a rate-one exponential at a nonnegative value
adds that value to a fresh exponential. Their slacks thus have laws
$(d_l-u_i)_++\Exp(1)$, each with density bounded by one, with no shift
when $d_l\le u_i$.

\subsection{Successors, collisions and the effect of one change}
\paragraph{Good column potentials.}
Let $m=\lfloor n/2\rfloor$ and set
\[
          Y=\sum_{j<m}j\Delta_j,\qquad G=\{Y\le1\}.
\]
The summands are independent exponentials of rates $n-j$. By comparing
the harmonic sum to its integral, $\E Y\le\log 2$, and
$\sum_{j<m}(n-j)^{-2}\le2/n$. For $\lambda=n/32$,
\[
 \log \E e^{\lambda Y}
  =-\sum_{j<m}\log(1-\lambda/(n-j))
  \le\lambda\log 2+2\lambda^2/n ,
\]
using $-\log(1-x)\le x+x^2$ for $0\le x\le1/2$.
Hence $\PP(G^c)\le e^{-c_0 n}$ with
$c_0=(1-\log 2)/32-2/32^2>0$.
On $G$, $n a_m\ge b_m=e^{-Y}\ge e^{-1}$.

A separate bound controls the largest potential. At $\lambda=n/4$,
$\lambda/[j(n-j)]\le1/2$, so
\[
 \log\E e^{\lambda d_n}
   \le \sum_{j<n}\frac{n}{2j(n-j)}=O(L),\qquad
 \PP(d_n>y)\le \exp[-ny/4+O(L)] .
\]
This gives $\exp[-25L^2+O(L)]$ at $y=100L^2/n$ and
$\exp[-n^{1/5}/4+O(L)]$ at $y=n^{-4/5}$. Also $a_1\le d_n+1/n$,
since $f\le1$ and $f(d_n+x)=f(d_n)e^{-nx}$ for $x\ge0$.

\paragraph{Independent successors before conditioning.}
Fix $d$ and a root $j$. Independently for each $i\ne j$ choose a
successor $l\ne i$ with probability $w_{il}/D_i$. Requiring every vertex
to reach $j$ gives exactly the tree law oriented toward $j$, since each
such orientation occurs with its tree weight divided by the common
denominator $\prod_{i\ne j}D_i$. The probability of the conditioning
event is
\[
 q_j=\frac{Q}{\prod_{i\ne j}D_i}
       \ge\frac{b_j}{n}\ge\frac{j a_j}{n}.
\]
Here $D_i\le b_i$ and $b_1=1$. On $G$ we have $b_j\ge e^{-1}$ for
$j\le m$. Therefore
\[
       \sum_j\frac{a_j}{q_j}
         \le en\sum_{j\le m}a_j+n\sum_{j>m}\frac1j\le5n .
\]
In particular an upper bound uniform over roots before conditioning
can be multiplied by $5n$ after conditioning and averaging over $J$.
This uses the law of $J$ given $d$ before further conditioning on row
heights. For root 1 alone the conditioning costs a factor at most $n$.

\paragraph{Collisions on prescribed paths.}
On $G$ each transition probability to $l\le m$ with $l\ne i$ is at
least $1/(3n)$. For $i\le m$ use $D_i\le1$ and $a_m\ge1/(3n)$.
For $i>m$ use $w_{il}=a_i$ and $D_i\le n a_i$. Thus for large $n$ the
successor law contains a mixture component of weight $1/10$ uniform
on $[m]\setminus\{i\}$.

In the independent experiment for a fixed root prescribe an ordered
list of starts and nonnegative path lengths with $z\le n$ total steps.
The probability of obtaining simple, mutually vertex-disjoint paths
is at most
\[
                   2e^{-cz^2/n},\qquad c=1/1600 .
\]
To see this, explore in order, stopping at any repeated vertex
(including a repeated start) or any request for a step from the root.
Before stopping, each requested successor is fresh. Use a fresh mixture
coin per step, drawing unused coins even if stopped early. With probability
at least $1-e^{-z/80}$ there are at least $z/20$ uniform coins. Conditional
on the coin pattern and success so far, if there were $h$ previous
uniform targets, they are distinct members of $[m]$. At most one of
them is excluded from the next uniform draw. Its chance of a repeat is
at least $(h-1)_+/m$. Multiplying the bounds for avoiding repeats over
$h=0,\ldots,H-1$ gives at most $e^{-(H-1)(H-2)/(2m)}$ for $H\ge2$
uniform coins. If $H\ge z/20\ge4$, this exponent in absolute value is
at least $z^2/(1600n)$. The coin failure probability also satisfies
the claimed Gaussian bound since $z\le n$. For $z<80$ the displayed
upper bound exceeds one for large $n$.

\paragraph{Diameter and rerooting.}
For any specified removed row, orient the tree toward rank 1. If its
undirected diameter exceeds $2z$, some vertex has a path of at least
$z$ steps toward 1. Taking the first $z$ steps, applying the preceding
bound, paying $1/q_1$ and summing over the $n$ starts gives, for
integers $1\le z\le n$,
\[
    \PP\{\operatorname{diam}(T)>2z\}
       \le e^{-c_0 n}+2n^2e^{-z^2/(1600n)} .
\]
In particular for $p\in\{2,13/5,3\}$ and
$z=\lceil1000\sqrt n L^{p/2}\rceil$, even the union over all $n$
removed rows has probability at most $e^{-100L^p}$ for large $n$,
since $1000^2/1600=625$.

Changing an entry of row $r$, including forbidding it, leaves the
rectangular matrix unchanged. The optimum is still given by a minimum
of $C_{rj}+d_j$ over allowed choices and the corresponding orientation.
When the winner changes, exactly the edges along the path joining the
old and new roots reverse. Thus the number of changed rows is at most
$1+\operatorname{diam}(T)$, regardless of the size of the change.

\subsection{Counting the assignments in a cost window}
For any matrix $B$ write $N_B(t)$ for the number of assignments of
cost at most its assignment minimum plus $t$, where $t\ge0$.
Consider again the fresh full exponential matrix. Index rows by their
optimally assigned columns. An assignment is now a permutation of
columns and every nonfixed tight arrow goes to its tree parent toward
$J$. Its nontrivial cycles must each use at least one nontight arrow,
since the tree orientation has no cycle.

\paragraph{Encoding a competitor.}
Suppose there are $k\ge1$ nontight arrows. Erasing them from the
nontrivial cycles leaves $k$ disjoint directed paths of tight arrows,
allowing a single vertex as a path with zero steps. For each unordered
family there are at most $k!$ bijections from the ends to the starts.
Keep only reconnections consisting of $k$ genuine nontight arrows.
Conditional on the tree, labellings, potentials, root and heights,
the $k$ specified cells are distinct and their slacks are independent
with densities at most one. Hence the probability that the cost excess
is at most $t$ is bounded by the nonnegative simplex volume $t^k/k!$,
obtained by successively integrating the last coordinate from zero to
the remaining allowance. This applies to every such reconnection before
the nontight costs are inspected. Each unordered family has exactly
$k!$ orderings, since its paths are disjoint and nonempty in vertices.
We can therefore bound the conditional expected count by the number of
ordered families times $t^k/k!$.

\paragraph{Summing over lengths.}
For $z$ total steps there are at most $n^k$ ordered starts and
$\binom{z+k-1}{k-1}$ ordered choices of lengths, by placing $k-1$
separators among $z$ steps. Each prescription gives at most one family
in a given oriented tree. Integrate out the heights and labels, apply
the collision estimate for each root and then the bound on
$\sum_j a_j/q_j$. Thus on $G$,
\[
 \E[N_B(t)\mid d]\le
 1+10n\sum_{k=1}^n\frac{(nt)^k}{k!}
       \sum_{z=0}^{n}\binom{z+k-1}{k-1}e^{-cz^2/n}.
\]
For $x=\sqrt{2ck/n}\le1$ completing a square gives
$-cz^2/n\le k/2-xz$. Extending the inner sum to infinity and multiplying
$k$ geometric series bounds it by
\[
      e^{k/2}(1-e^{-x})^{-k}
        \le \left(\sqrt{2e/c}\,\sqrt{n/k}\right)^k ,
\]
using $1-e^{-x}\ge x/2$. Now $k!\ge(k/e)^k$ and
$e\sqrt{2e/c}<256$. The following bound thus holds conditionally on
each such $d$ and, after integration, in the form
\[
 \E[\mathbf 1_G N_B(t)]
     \le 1+10n\sum_{k=1}^n
       \left(\frac{256n^{3/2}t}{k^{3/2}}\right)^k . \tag{2}
\]
In particular, for $b=256n^{3/2}t>0$, differentiating gives
$\max_{x>0}x\log(b/x^{3/2})=3b^{2/3}/(2e)$.
The right side of (2) is at most $1+10n^2\exp(3b^{2/3}/(2e))$.
This last bound also holds at $t=0$, when $N_B(0)=1$ almost surely.
Hence $\log\E[\mathbf 1_G N_B(t)]=O(L+nt^{2/3})$ uniformly for $t\ge0$.
\paragraph{Simultaneous elementary bounds.}
Give each cell an independent filler of law $1+\Exp(1)$. For a cell set $F$ let $B_F$ contain the fillers on $F$ and the original costs elsewhere. For fixed $F$ the density ratio against the full law is at most $e^{|F|}$. The union cost through $5L+2$ cells is at most $e^{9L^2}$ eventually, by $\sum_{j\le5L+2}(en^2)^j$. Consequently the diameter bound just proved holds with high probability for all these matrices and every removed row. Each extra deletion changes at most $1+2\lceil1000\sqrt n L\rceil$ rows, by rerooting and the filler property below.

At $p=200L/n$ every set of $k\le n/4$ vertices on either side has more than $2k$ neighbors and every opposite pair of sets of size $\lfloor n/4\rfloor$ has an edge, even after $5L+2$ deletions, with high probability. Indeed the expected count going outside a proposed set of $2k$ neighbors is at least $50kL$, so the probability of at most $5L+2$ edges is at most $e^{-50kL/8}$, summable over at most $2n^{3k}$ choices per $k$. For the rectangles the failure bound is $4^n e^{-\Omega(nL)}$. 
Here the edge probability is $1-e^{-p}\ge p/2$.
Contract any assignment by drawing a cheap arc from a row to the row
holding the target column. Forward and backward balls double to size
above $n/4$ within $L$ steps by the two neighbor bounds. A cheap edge
from the former to the latter proves diameter at most $2L+1$. A nonloop outgoing arc and a shortest return give a cheap cycle through any specified row. Thus each additional prohibition increases the assignment minimum by at most $(2L+2)p$, and any matched entry above $b_0=1000L^2/n$ can be removed saving more than $T_*$. Indeed the other removed costs are nonnegative, and
$b_0-(2L+2)p>T_*$ eventually. This argument works on every filled
matrix, using cheap arcs outside the deleted set. All fillers exceed
$b_0$ eventually. Thus they implement deletions even throughout these
cost windows, and the diameter argument applies at the parent of each
deletion. The original graph of entries at most $b_0$ has maximum degree at most $3000L^2$ on both sides with high probability by the upper-tail bound of Section~\ref{sec:prob} with mean at most $1000L^2$, followed by a union over $2n$ endpoints. We use all these statements simultaneously.

\section{How many rows are cheap to change?}\label{sec:price}
\sub{Uniform lower and upper bounds on deletion prices}

\lbl{Price lemma.}
Consider a full matrix of independent rate-one exponential costs and let $L=\lceil\log_2 n\rceil$. For a set $F$ of forbidden cells let $P$ minimize the assignment cost subject to those prohibitions. Write $g_i$ for the increase when the cell $(i,P(i))$ is forbidden as well, and
$m_F(t)=\#\{i:g_i\le t\}$. For all sufficiently large $n$, simultaneously for every $|F|\le 5L$ and every $t$ in the indicated range,
\[
       10^{-6}n^2t\ \le\ m_F(t)\ \le\ 100 n^2t,
       \qquad L^a n^{-3/2}\le t\le 1/n .
\]
The failure probability is at most $\exp[-\Omega(L^p)]$ for either
$(a,p)=(4,13/5)$ or $(5,3)$.

\lbl{Proof.}
First take $F=\varnothing$. Put $c_i=C_{i,P(i)}$, write $P_i$ for the optimizer after the extra prohibition in row $i$, and put $S_i=\{j:P_i(j)\ne P(j)\}$. All optima are unique almost surely. Define
\[
 q=1000/n,\qquad D=1+2\lceil 1000\sqrt n L^{p/2}\rceil,
 \qquad T=L^p .
\]
Except with probability at most $e^{-100T}$, we have
\[
          \max_i |S_i|\le D,\qquad \#\{i:c_i<q\}\ge 3n/4 . \tag{P1}
\]
Indeed the single-path estimate of Section~\ref{sec:prob} bounds the probability of diameter above $2z$ for any one removed row by
$e^{-\Omega(n)}+2n^2 e^{-z^2/(1600n)}$ for $1\le z\le n$. Use $z=\lceil1000\sqrt n L^{p/2}\rceil$, take a union over rows, and reroot as in Section~\ref{sec:prob}. For the other assertion every rectangle with both sides of size $\lfloor n/10\rfloor$ contains a cell cheaper than $q$ except with probability at most $4^n\exp[-q\lfloor n/10\rfloor^2]$. Contract the optimal matching and direct each cheap cell from its row to the row holding its column. The rows with $c_i\ge q$ induce an acyclic digraph, since a directed cycle would improve the matching. If there were more than $n/4$ such rows, the last and first $\lfloor n/10\rfloor$ vertices in a topological ordering would contradict the rectangle property.
Such an order is obtained by repeatedly removing a vertex of indegree
zero, which exists since following predecessors indefinitely produces a
cycle in a finite graph.

\sub{Two exponential tilts of the same score}
Fix $L^a/(20n^{3/2})\le w\le 1/n$. Set
\[
 b_i=\min(c_i/q,1),\quad h_i=e^{-g_i/w},\quad
 G_w=\sum_i (b_i+w/q)h_i,\quad R_w=nw/q,\quad H_w=R_w/T.
\]
In the calculation abbreviate the last three quantities by $G,R,H$. We have $D/H=o(1)$ uniformly, since $a>3p/2$, and $w/q\le 1/1000$.
Use the vector field with value $v_i=w b_i(1-h_i)$ in cell $(i,P(i))$ and zero in all other cells. For a scalar function $f$, write $\partial_v f$ for its directional derivative along this field within each smooth region. There $\partial g_i/\partial c_j=-\mathbf 1_{j\in S_i}$ and $i\in S_i$. After division by the exponential density, the divergence against that density is
\[
 B=\frac{w}{q}\#\{i:c_i<q\}-G
       +\frac{w}{q}\sum_{i:c_i\ge q} h_i-\sum_i v_i .
\]
Moreover
\[
 0\le\partial_v G
 =\sum_{i:c_i<q}\frac{v_i}{q}h_i
  +\frac1w\sum_i(b_i+w/q)h_i\sum_{j\in S_i}v_j
 \le R+G\max_i|S_i|.
\]
For $\phi_-(x)=e^{-x/H}$ and $\phi_+(x)=e^{\min(x/H,4T)}$ we have
\[
               \E\big[\phi_\pm(G) B+
                  \phi_\pm'(G)\partial_v G\big]=0. \tag{P2}
\]
To justify this identity, integrate each weighted component against the product density in its own cell coordinate, fixing all other prices. The density times the component vanishes at zero and infinity. On a fixed optimum interval the competitor costs are continuous piecewise affine minima, so the component is continuous and piecewise smooth even at a change of best competitor. At a switch of the optimum from using the varied cell to avoiding it, the corresponding $g_i$ tends to zero on the using side. The component thus tends to zero even if $G$ jumps. This proves (P2) by one-dimensional integration and summation.
For fixed $n,w$, the score, both tilts and all their piecewise derivatives
are bounded by finite constants. The product with the density therefore
permits integration in this order. Ties on an open interval of the varied
price between two different assignments with the same slope are excluded
for almost every choice of the other entries by continuity of any one
differing entry. The capped exponential is Lipschitz on the range involved, and its derivative at the kink can be assigned either one-sided value where the inner derivative vanishes. Because the optimum switch points and competitor-change points form a finite set on each one-dimensional fiber for almost every choice of the remaining matrix entries, and the weighted component vanishes continuously at every optimum switch point where $G$ can jump, the one-dimensional fundamental theorem of calculus applies on each open subinterval and sums without boundary leakage. Codimension-two tie sets have zero Lebesgue measure and do not affect the Fubini integration.

\sub{Tail bounds and transfer to all prohibitions}
On (P1), using $\sum_i v_i\le nw=qR$, the integrand in (P2) divided by $\phi_\pm(G)$ is bounded below for the negative tilt by $0.7R-1.1G$, and above for the positive tilt by $1.1R-0.9G$, for large $n$. These estimates use $D/H=o(1)$ and $1/H=o(1)$. Even off (P1) the absolute value of either integrand is $O(n^2 e^{4T})$, since $G\le2n$ and $H\ge1$.

For the negative tilt the integrand is at least $0.4R e^{-T/4}$ on $G\le R/4$ within (P1). It is nonnegative up to $R/2$, and any negative part on (P1) has size at most $O(n)e^{-T/2}$. For the positive tilt it is at most $-0.7R e^{2T}$ on $G\ge 2R$ within (P1), is nonpositive from $3R/2$ upward, and any positive part on (P1) has size at most $O(n)e^{3T/2}$. The exceptional expectation is $O(n^2 e^{-96T})$. As $T\gg\log n$, equation (P2) gives
\[
             \PP\{G_w\notin [R_w/4,2R_w]\}\le e^{-\Omega(T)}. \tag{P3}
\]

Take $w=t/20$. Deterministically,
\[
                  G_w\le 2m_\varnothing(t)+e^{-10}G_{2w}.
\]
Indeed a term with $g_i>t$ has $e^{-g_i/w}\le e^{-10}e^{-g_i/(2w)}$. Applying (P3) at both scales gives $m_\varnothing(t)\ge R_w/10=n^2t/200000$ except with probability $e^{-\Omega(T)}$.

For the upper bound repeat the positive-tilt calculation with $q=w=t$, $R'=n^2 t$ and $H'=R'/T$ replacing the tilt scale $H$. Use $G'$ for this new score. In addition to the displacement bound of (P1), require that at most $2R'$ matrix cells cost less than $t$, which fails with probability $e^{-\Omega(R')}$ by a binomial tail. Then
\[
       B\le 2R'-G'/2,\qquad 0\le\partial_v G'\le2R'+DG'.
\]
The first inequality holds because the coefficient of $h_i$ in $G'$ is exactly two when $c_i\ge t$. In the second inequality the first sum in the derivative uses only the cells of price below $t$. Use $\phi(x)=\exp(\min(x/H',10T))$ in (P2). Since $D/H'=o(1)$, the normalized integrand is at most $2.1R'-0.45G'$. It is nonpositive for $G'\ge5R'$ and the integrand itself is at most $-R'e^{8T}$ for $G'\ge8R'$. Its positive part on the good event is bounded by $O(n)e^{5T}$, and the exceptional expectation is $O(n^2e^{-89T})$. Thus $G'\le8R'$ except with probability $e^{-\Omega(T)}$. Each $g_i\le t$ contributes at least $e^{-1}$, giving $m_\varnothing(t)\le 8e n^2t$.

Apply the estimates on a doubling grid starting at $L^a n^{-3/2}$, also including the endpoint $1/n$. Monotonicity of $m_\varnothing$ loses at most a factor two in either direction. There are $O(L)$ grid points.

Finally, for each set of at most $5L$ cells replace its entries by independent $1+\mathrm{Exp}(1)$ fillers. The combined density-ratio and union cost is at most $\sum_{j\le5L}\binom{n^2}{j}e^j=e^{O(L^2)}$, absorbed by the error since $p>2$. The fillers implement the prohibitions simultaneously for both the optimum and every extra single deletion. Indeed at threshold $1/8$, every vertex has at least $n/12$ cheap neighbors on each relevant side and every rectangle with side sizes at least $n/20$ has at least a constant times $n^2$ cheap edges, except with probability $e^{-\Omega(n)}$ by binomial tails and a union bound. After ignoring $5L+1$ cells, any assignment using a filler can be improved. In its contracted digraph take the cheap out-neighbors and in-neighbors of the affected vertex, omitting that vertex. A cheap edge between distinct members of the two sets gives a directed triangle replacing the filler at total new cost below $3/8$. Thus the same price bounds hold with actual prohibitions. This proves the lemma. \hfill$\square$

\section{Exposing only the needed cycle sets}
\label{sec:expose}
Keep the matrix in an arbitrary initial column order, calling the columns unlabelled to emphasize that they have no city names yet. Independently give the column $M_0(i)$ city name $\pi(i)$ for a uniform permutation $\pi$. Conditional on the entire matrix this is a uniform column relabelling. Thus the labelled matrix has the required law. For a second assignment $M$ the resulting permutation is $\pi M_0^{-1}M$, composing right to left. A clause from a cycle of $M_0$ on row set $S$ simply says to differ from $M_0$ somewhere on $S$. Thus the optimization that determines $P$ uses only the matrix and the first batch's row sets.

\paragraph{Projection facts.}
For a permutation $\rho$, write $\rho[D]$ for the permutation on $D$ obtained by erasing all other points from its cycles. When $\sigma$ is supported on $D$, $(\rho\sigma)[D]=\rho[D]\sigma|_D$ and cycles missing $D$ are unchanged. Starting from $i\in D$,
move first to $\sigma(i)$ and follow $\rho$ until reentry in $D$.
Every intervening point is fixed by $\sigma$. Left multiplication by
a permutation supported on $D$ also passes to the projection, since
only the destination of the last step changes. When $\lambda$ is uniform on $N$ points conditional on minimum cycle length at least $s$, for $2\le N$ and $1\le s\le N$, and any fixed permutation $\gamma$,
\[
 d_{\rm TV}(\mathcal L(\lambda\gamma),\mathcal L(\lambda))
        \le 2s|\operatorname{supp}\gamma|/(N-1).              \tag{3}
\]
Indeed one transposition can exit the permitted set only by splitting a cycle with sites at distance below $s$ in one direction. Swapping successors in different cycles joins them and
swapping in the same cycle cuts it into the two cyclic distances.
Given one site, at most $2(s-1)$ other sites lie that close and their
labels are exchangeable by conjugation. The distance between uniforms
on a set and its translate equals the fraction leaving the set, because
the two sizes are equal. Factor each $h$-cycle into $h-1$ transpositions
about its first point and telescope by adding factors on the left of
the right multiplier. Right translation of both laws by the common
suffix preserves their distance. This proves (3).

\paragraph{First exposure and comparison.}
Reveal all cycles of $\pi$ shorter than $s_0$, with union $U$. With high probability there are at most $4L$ because $\E 2^{\#\mathrm{cycles}}=n+1$ by sequential insertion and $(n+1)2^{-4L}=o(1)$. We can also restrict to $|U|\le \ell s_0$ with high probability since $\E|U|=s_0-1$. The row set $U$ conditional on size is uniform. The expected number of cells of cost $\le b_0$ off the $M_0$ matching between $U$ and $M_0(U)$, conditional on a matrix with the degree bound and this size, is $O(L^2 |U|^2/n)=o(1)$. With high probability there is no such cell. The optimum $P$ is the assignment optimum after deleting one omitted arc per first clause, since any cheaper assignment surviving those prohibitions would satisfy every first clause. Hence all its cells are cheap and
\[
            |\operatorname{supp}(M_0^{-1}P)|=O(\sqrt n L^2).
\]
No cycle of the labelled $P$ can be contained in $U$, since all its internal arrows would be original and those cycles are forbidden.

Let $D=[n]\setminus U$. Conditional on the exposure, $\lambda_0=\pi|_D$ is uniform with minimum cycle length at least $s_0$. Write $\pi_0$ for the exposed cycles extended by identity on $D$. The projected labelled $P$ is $\lambda_0\gamma_0$ where $\gamma_0=(\pi_0 M_0^{-1}P)[D]$, since the final step back into $D$ applies $\lambda_0$. Its right factor fixes every point of $D$ fixed by $M_0^{-1}P$. By (3) we may replace this projection, with error $o(1)$ in total variation, by a fresh uniform permutation $\lambda_1$ of $D$ with minimum cycle length at least $s_0$. All subsequent arguments may use this ideal experiment. Formally the full labelled $P$ is recovered by inserting the known strings of $U$ after their departure rows in $D$, with the final destinations specified by the projection. This deterministic reconstruction also recovers all column labels via $P$. We keep the initially exposed clauses fixed in the ideal experiment, even if reconstructing the labels would create an additional short cycle of $M_0$ elsewhere. Couple the fresh and actual projections with mismatch probability bounded by (3). On agreement the reconstructed labels coincide, so the first list is exact and the searches coincide when the second exposure below also passes its check. No conditioning on the absence of additional cycles in the ideal reconstruction is needed.

\paragraph{Second exposure.}
Reveal the cycles of $\lambda_1$ below $s_1$ and call their union $V$. With high probability there are at most $100\ell$ such cycles. For use here and below, if $p_j(s)$ is the probability of no cycle below $s$ on $j$ points, then $p_0=1$, $p_j=0$ for $0<j<s$ and $jp_j=\sum_{a=0}^{j-s}p_a$ for $j\ge s$ by the cycle of a specified point. For $s\le j<2s$ this gives $1/j$.
For $j\ge2s$ use the initial 1 and $j-2s+1$ terms with indices
at least $s$. The bounds $1+(j-2s+1)/(2s)\ge j/(2s)$ and
$1+(j-2s+1)/s\le j/s$ propagate $1/(2s)\le p_j\le1/s$. Counting ordered distinct cycles of prescribed lengths gives the product of the reciprocal lengths times $p_{|D|-u}(s_0)/p_{|D|}(s_0)$, where $u$ is their total length. For $d=\lceil100\ell\rceil$ and $u\le ds_1=o(n)$ that ratio is at most two, so the chance of at least $d$ cycles is at most
$2(\sum_{j=s_0}^{s_1-1}1/j)^d/d!=o(1)$.

Given lengths, $V$ is uniform in $D$. There are at most $|U|$ departure rows for inserted strings. The probability that $V$ meets one is $O(|V||U|/n)=o(1)$. Hence the just revealed cycles are actual cycles of $P$ and exactly the second batch used by the algorithm. In this experiment the two batches of row sets, sampled in order, are independent of the unlabelled costs. When estimating a failure we may ignore any of the high-probability checks just imposed, adding their failure probabilities at the end. In particular we do not condition the matrix distribution on passing the checks. On failures of the reconstruction checks, use the same independently generated row sets as abstract clauses, with the second batch referring to the columns assigned by $P$.

There are, with high probability, no cells of cost $\le b_0$ between $U$ and $P(V)$ or between $V$ and $M_0(U)$. The conditional expected counts are $O(L^2|U||V|/n)$ using the maximum degree and the uniformity of $V$ given the matrix and first batch. Similarly there are no such cells between $V$ and $P(V)$ off the $P$ matching, by $O(L^2|V|^2/n)=o(1)$. These assertions use $|V|\le100\ell s_1$. In the labelled instance the column sets for $U,V$ are exactly $M_0(U),P(V)$. It follows that $Q_2$, which is optimal in a subproblem with at most $5L$ prohibitions, has no cycle wholly in $U\cup V$. Each such cycle would have to be a forbidden original or second-batch cycle.
\section{Paying for the ordinary search}\label{start:integral}
We continue in the ideal experiment. For a prefix of the clauses let its constrained optimum be the cheapest assignment satisfying that prefix. This is well defined for the sets here even before the city labels are supplied. Prohibiting one cell per clause leaves an assignment because fewer than $n$ cells cannot block all $n$ disjoint cyclic-shift assignments. At every optimum choose any witness tuple of one omitted cell per clause. That optimum is also the ordinary assignment minimum under its tuple.

\subsection{A weighted sum of increments}
Separate first-batch lengths into dyadic classes $2^j\le s<2^{j+1}$. Let $N_j$ be their counts and $u_j$ the total number of first-batch vertices through class $j$. For a second-batch clause use weight $u_+=|U|+s_0$. Call a class tiny if $2^j<L^2$. With high probability
\begin{align*}
 \sum_j N_j^2&\le 100L,\qquad \#\{\text{tiny clauses}\}\le 100\ell,\\
 \#\{\text{first clauses of length }\ge \sqrt n/L^{22}\}&\le100\ell. \tag{4}
\end{align*}
Indeed the joint falling factorial moments of the $N_j$ through total order four are those of independent Poisson variables of means $\mu_j=\sum_{s\text{ in class}}1/s\le1$. This follows by counting distinct disjoint cycles in a uniform permutation, since $4s_0<n$. Thus the sum of squares has expectation at most $2L+O(1)$ and variance $O(L)$ directly. Indeed $x^2=(x)_2+x$ and
$x^4=(x)_4+6(x)_3+7(x)_2+x$. Thus each second moment is at most
two and each fourth moment at most 15, and the squares in different
classes have zero covariance by the mixed factorial moments. For each of the two restricted counts the mean is at most $12\log L+O(1)$ and the variance is at most the mean by the same counting, giving (4). We have
\[
 \sum_j \frac{u_j}{2^j} N_j
 \le 2\sum_{h\ge0}2^{-h}\sum_j N_jN_{j-h}
 \le4\sum_j N_j^2,\qquad
 \max_j \frac{u_j}{2^j}\le 40\sqrt L.                           \tag{5}
\]
Use zero counts outside the class range. The second estimate follows by bounding each $N_j$ by $10\sqrt L$.

Let $\Delta_j$ denote the increase in the constrained minimum on imposing the entire class $j$. We claim that with high probability
\[
       \sum_{j\ {\rm not\ tiny}} nu_j\Delta_j\le10^{11} L,
       \qquad A_2-A_1\le 10^3\ell^2 L^{12}/n^{3/2}.              \tag{6}
\]
To prove the first inequality we may expose the clauses within a class in a uniformly randomized order since only the two endpoint optima enter $\Delta_j$. Conditional on the length data, expose disjoint row sets of those lengths one at a time. The remaining sets are uniform on unused rows.
For the first batch the second length law depends only on the remaining size, so supplying these lengths costs no information about identities. Given a uniformly sampled $s$-set on at most $n$ remaining rows, the chance of avoiding $m$ marked rows is at most $(1-m/n)^s$ by sampling successively. Fix the unlabelled matrix satisfying the simultaneous price lemma. Given the past, choose a witness tuple $F$ for the present constrained minimum. The next clause has size $s$. If the optimum already satisfies it the increment $\alpha$ is zero. Otherwise forbidding a currently matched arc in its row set enforces it and preserves all preceding clauses, so $\alpha$ is bounded by the minimum individual deletion price there. For $L^5/n^{3/2}\le x\le1/n$, the price lemma supplies at least $10^{-6}n^2x$ eligible rows. Removing the exposed rows costs at most $|U|+|V|\le\sqrt n/L^{1.1}$, eventually less than half this lower bound. Thus, with $c=10^{-7}$,
\[
          \PP(\alpha>x\mid\text{past})\le \exp(-cnsx).         \tag{7}
\]
This argument also applies in the second batch after the first sets have fixed $P$, with its own anchor arcs on the new sets. Length data may be taken without the identities that break ties. The row sets in the ideal experiment are then sampled uniformly, even given both batches' length data.

For nontiny first-batch clauses use $x_0=1/(ns)\ge L^5/n^{3/2}$. The chance of ever exceeding $1/n$ is $o(1)$ by (7). The truncated variables $ns\min(\alpha,1/n)$ are conditionally dominated by $1+\Exp(c)$. Iterating conditional quantile couplings bounds their weighted sum by the sum of independent such variables with weights $u_j/2^j$, as $s\ge 2^j$. By (5) the dominating sum has mean at most $400(1+1/c)L$ and variance at most $c^{-2}(40\sqrt L)(400L)$. Chebyshev gives the first assertion. For the second batch take $x=\ell/(n s_0)$ in (7). Its chance of any violation is at most $100\ell e^{-c\ell}=o(1)$. Multiplying by the number of clauses gives the second assertion. Both random-order arguments concern quantities invariant under the rearrangements used in their proofs.

\subsection{The remaining permutation at the second optimum}
We require the displacement of $Q_2$ from $P$. The following stability observation lets us reuse almost all the same deleted cells. If $W_0$ is the union of first clauses of length below $\sqrt n/L^{22}$ then $|W_0|\le4\sqrt n/L^{21}$ on the count event. With probability tending to one, every assignment satisfying the first clauses and within $v=L^{14}/n^{3/2}$ of $A_1$ agrees with $P$ on $W_0$. In fact fix the first row sets and all costs except $x=C_{ij}$. There are at most two possible unrestricted anchors, on intervals according as the anchor uses the cell or avoids it. Within either interval the constraints are fixed. If $P$ avoids this cell while a competing assignment through $A_1+v$ uses it, then $x$ lies in an interval of length $v$ since the best costs using and avoiding the cell are $x+b$ and $a$ for fixed constants. Empty classes contribute nothing. Sum over all $n$ columns of all rows of $W_0$, choosing a competitor's new cell. The probability is at most $2n|W_0|v=o(1)$. This uses independence of the row sets from the unlabelled costs.

By (6), $Q_2$ is such a competitor. Choose identical witnesses on $W_0$ for the two optima. Their other witnesses number $O(\ell)$ by (4) and the second-batch count. Starting from the common prohibitions and adding the rest on each side, the one-deletion diameter bound gives
\[
                  |\operatorname{supp}(P^{-1}Q_2)|=O(\sqrt n L\ell).
                                                                    \tag{8}
\]
Let $D_2=[n]\setminus(U\cup V)$. Before revealing any further labels the permutation $\lambda_1|_{D_2}$ is uniform with minimum cycle length at least $s_1$. The full labelled $P$ can be written $(\lambda_1|_{D_2})P_0$, extending the left factor by identity, with $P_0$ known. Indeed insert the known strings through $U$ in the permutation that equals the exposed cycles on $V$ and identity on $D_2$. In particular $P_0[D_2]$ is the identity. For the labelled $Q_2$ the projection is
\[
             (\lambda_1|_{D_2})\, (P_0P^{-1}Q_2)[D_2].
\]
Any point in $D_2$ fixed by both $P_0$ and $P^{-1}Q_2$ is fixed by the right factor. At most $|U|$ points of $D_2$ have a string inserted. By (3), (8), replacing this projection by a fresh uniform permutation of girth at least $s_1$ costs $O(\ell L^{-0.23})=o(1)$ in total variation. Here girth means shortest cycle length. We already excluded cycles wholly outside $D_2$. These comparisons require only one selected optimum in each phase. All data used to select it, including any fixed rule for witnesses and the independent fillers, are known before the last permutation is sampled.
\subsection{Path budgets}
Consider any ordinary path from the root through a node of cost at most $A_2+T_*$ in either search. Allow paths in the entire tree independently of the stopping rule. Write $\delta_i$ for the assignment minimum increase at its $i$th deletion, so $\delta_i\ge0$. A clause can be branched on at most once along this path, since it loses a required cell permanently. Each step has weight $u_j$ for the class branched on or $u_+$ for a second-batch step. Replace the weight by the maximum so far, denoted $h_i$. Call steps before the first nontiny or second-batch step initial steps. For the other steps,
\[
                  \sum_{\rm other} n h_i\delta_i\le10^{12}L.       \tag{9}
\]
Represent $h_i$ by integrating the indicator that it exceeds a level $x$ between 0 and $u_+$. At the first crossing of $x$ all clauses in classes of weight at most $x$ were satisfied by the parent, because the first violated clause is used. For $x$ below the total tiny weight, start counting only at the first noninitial step, whose parent satisfies every tiny clause. Hence the sum of subsequent increases, including the crossing, is bounded by the terminal cost minus the constrained minimum through all those earlier classes. If no crossing occurs the contribution is zero. Integrating and telescoping bounds the left side by
\[
       n\sum_{j\ {\rm not\ tiny}}u_j\Delta_j+
          n u_+(A_2-A_1+T_*).
\]
More explicitly, treat all the second clauses as a single class
of weight $u_+$. At a level $x$ the bound after crossing is $T_*$
plus each increment of a nontiny or second class of weight greater than
$x$. Each such increment is thus counted for exactly its class weight
in this upper integral. If the path has no noninitial step the left
side is zero. The first term satisfies (6). The rest is $O(\ell^3)+o(1)$ since $u_+\le(\ell+1)s_0$. This proves (9) even if a smaller skipped clause later becomes violated.

\subsection{An integral over the deleted prices}
\label{sec:reverse}
Fix the two ordered lists of row sets in the ideal experiment satisfying the size and count bounds above. In particular $|U|+|V|\le\sqrt n/L^{1.1}$. The cells named in the clauses can depend on the entire unlabelled matrix. The following estimate charges any nonnegative measurable function $J(B)$ of a terminal filled matrix, also allowed to depend on the fixed row sets. Summing over all ordinary paths of both searches through nodes of cost at most $A_2+T_*$, restricted to the good events giving (9) and the simultaneous elementary bounds, we have
\[
        \E\sum_{\rm paths} J(B_F)
                 \ \le\ n^{300}\E J(B),                        \tag{10}
\]
where $F$ denotes the path's deleted set, the indicator of the good events is understood on the left and $B$ on the right is a fresh exponential matrix. This estimate is uniform over eligible lists. The expectation on the left is taken over the original independent matrix and fillers with those lists fixed.

Fix the depth $d\le5L$, the number of initial steps, and the positions of the at most $100\ell$ second-batch steps. Round $h_i$ on noninitial steps up to a power of two $b_i$. These profiles are nondecreasing with at most $L+2$ possible values. Including the phase and depth choices there are at most $2^{20L}$ specifications for large $n$, by stars and bars and the bound $2^d$ on subsets of positions. The noninitial variables $y_i=nb_i\delta_i$ have sum at most $2\cdot10^{12}L$.
The cheap-cycle argument of Section~3 also works with one entry forced. Delete its matched vertex after contraction. Each neighborhood of a surviving $k$-set loses at most one vertex, leaving at least $2k$ for $k\le n/4$. The rectangle bound still applies. Thus a cheap cycle of length at most $2L+2$ through any other row avoids the forced entry. Switching removes any filler used there at cost at most $(2L+2)200L/n<1$ eventually.\par
Temporarily fix the ordered tuple of $d$ different forbidden cells. In that order they determine at most one path per search, since each node has at most one child for any given deleted cell. In the integral take as base the whole terminal filled matrix. Its density costs at most $e^d$ relative to a fresh matrix. Integrate the original values of the $d$ cells separately at densities at most one. Restore these values in reverse order. If the current minimum is $a$ and the minimum forced to use a candidate cell with its value set to zero is $b$, the original value is
\[
                         x_i=a-b-\delta_i .
\]
Indeed the parent used this arc and the filler acts as a deletion at the child. The current matrix, $a$ and $b$ depend only on the base, the restored suffix and the candidate cell. The successive one-dimensional substitutions therefore have unit absolute Jacobian in the $\delta_i$. Negative or inconsistent values are discarded.
Explicitly, for this fixed tuple $F$, the path budget (9) and the cheap-graph property ensuring that every filler acts as a deletion depend only on the original matrix and the deterministic fact that every filler exceeds $1$, so the good-event indicator is bounded above by an indicator depending solely on $(B_F, x_1, \ldots, x_d)$. Integrating unused fillers out first therefore leaves this upper-bound indicator unchanged.
The base consists of the $d$ used fillers and the $n^2-d$ unchanged entries,
independent of the original deleted values. For fixed suffix, the reverse
formula defines a translation followed by reflection on the full line,
whether or not the resulting prefix will be legal. Extend each validity
indicator by zero. Integrate the earliest deletion variable first and
then successive variables by these substitutions. No derivatives of
the selected tuples, price minima, or stopping sets occur. Finite summation
and integration of nonnegative functions permit reordering. We can now
drop all validity tests except the row, profile and budget restrictions.
In particular we do not need to infer the identities of any fillers
from their numerical values.

Now sum over all ordered tuples for a fixed base and fixed increase variables. At each reverse step in the first batch after the initial steps, the row belongs to a union of at most $b_i$ rows, since its entire class and all preceding classes fit inside this bound. Any of $n$ columns can be charged. Thus $nb_i$ choices cancel the volume factor $1/(nb_i)$ exactly. At a second-batch step we can use $n|V|$ choices, losing at most $L^{13}$ after cancellation because $b_i\ge s_0$. An initial step has at most $n\cdot 200\ell L^2$ choices and $0\le\delta_i\le b_0$ by the cheap cycle. It costs only a polynomial in $L$. There are $O(\ell)$ such steps and $O(\ell)$ second-batch steps, so their combined extra loss is $\exp(O(\ell^2))$. The key is that the base includes the values of all still unknown fillers. No knowledge of their identities is needed for the reverse upper bound.

For $1\le d'\le 5L$ the remaining volume satisfies
\[
 \frac{(2\cdot10^{12}L)^{d'}}{d'!}
 \le \left(\frac{2e\cdot10^{12}L}{d'}\right)^{d'}
 \le (2e\cdot10^{12}/5)^{5L}<e^{140L}.
\]
The log of the middle expression increases up to $2\cdot10^{12}L$.
Dimension zero costs one. The total log charge is at most
$(140+20\log 2+5)L+O(\ell^2)<300\log n$ eventually.
This proves (10), including the empty tuple. We will apply (10) before proving (1). A path ending at $Q_2$ exists independently of (1), since at each violated clause one can choose an omitted arc of $Q_2$ and continue until all clauses are satisfied. Its endpoint then equals $Q_2$ by optimality and uniqueness. Thus (10) controls the geometry needed for the proof of (1) without assuming that bound.
\paragraph{What remains to prove.}
For a fresh matrix we will construct families of switches avoiding a prescribed set of rows. The main construction will have failure probability below $n^{-1000}$, so (10) applies. Its success on the remaining city labels need only have probability $1-o(1)$, because just one path to $Q_2$ is used for the upper bound on $Z$. The order of these two probability estimates is important.

\section{Many cheap exchanges from one assignment tree}
\label{sec:reservoir}
The gain comes from allowing many entry points for each long path.
A single closing chord on a preselected path loses this freedom.

\paragraph{Packing lemma.}
Use a full independent rate-one exponential matrix and the optimal assignment
as in Section~\ref{sec:prob}. Let $L=\lceil\log_2 n\rceil$,
$\ell=\max(1,\lceil\log_2 L\rceil)$, and let $L\le R\le L^4$ be an integer.
There are absolute constants $\varepsilon,c,C>0$ such that, writing
\[
 H=\lfloor\varepsilon\sqrt{n/R}\rfloor,\qquad a=C/(nH),
\]
the following constructions work except with probability at most
$n^{O(1)}e^{-cR}+e^{-\Omega(n^{1/10})}$.
One may prescribe in advance a fixed set of at most $\sqrt n$ rows to avoid. All reservoirs below avoid them. Identify rows with their assigned columns. A switch permutes the assigned
columns along a cycle of rows. Its length is its number of rows. An even switch has even length,
so its sign as a permutation is negative. In row coordinates applying
$\sigma$ to an assignment $M$ means replacing it by $M\circ\sigma$.
Each disjoint switch changes costs in its own rows, so their excesses add.
\begin{enumerate}
\item There are $R'=\Theta(R)$ disjoint sets of vertices, called reservoirs.
Each has $\Omega(n/R)$ possible entries, a common interval of $H$ vertices,
and $\Omega(H)$ exits of each of two colors. Each entry reaches every exit
by a tight directed path inside its reservoir, with between $H$ and $4H$
vertices including the endpoints. It contains the common interval.
The exit color prescribes the parity of that number of vertices.
\item We can use two independent directed graphs on the reservoirs, one
per color. For each ordered pair of distinct reservoirs the arc of a given
color is present independently with probability $D/R'$ for a large fixed
constant $D$. Every arc represents a chord of slack at most $a$ from an exit
of that color to an entry of the target. With the stated error, each graph has
$O(R')$ arcs. These product laws apply conditional on the reservoir data,
before imposing any good graph events.
\item There is a collection of $\Theta(R/\log R)$ pairwise disjoint
even switches, each of length $\Theta(H\log R)$, of combined excess at most
$Ra$. There are also families of at least $e^{cR}$ alternative single
switches of either prescribed parity, each of length $\Theta(RH)$ and excess
at most $Ra$. For any ordered pair of different trials in a family, the
first traverses $\Omega(R)$ reservoirs entirely missed by the second.
For each fixed nonnegative integer $h$, a proportion at least $2^{-h-1}$
of the trials avoids any specified $h$ reservoirs, for all sufficiently
large $n$. The single-switch families may be used instead of the disjoint
collection.
\end{enumerate}

\subsection{Exposing the paths}
Use the notation of Section~\ref{sec:prob}, with column ranks in increasing order of
potential $d_i$. Work on the event $G$ there and
$d_n\le n^{-4/5}$. By the exponential moment estimate at $n/4$ in
Section~\ref{sec:prob}, the additional failure probability is at most
$\exp[-n^{1/5}/4+O(L)]$.
For a fixed root $j$ first take the independent successor law before tree
conditioning. To bound exploration failures use the Markov chain with
transition matrix $\Pi$. Its indices are ranks. It is not the assignment $P$ from the first search. Set
\[
 \Pi_{iv}=w_{iv}/D_i\quad(v\ne i),\qquad \Pi_{ii}=0,\qquad
 D_i=\sum_{v\ne i}w_{iv}.
\]
For this chain only, allow a transition even at $j$. An actual path stops
on visiting $j$. Until a previously visited vertex or the root is met, the
successors exposed have the law of the chain.

Let $m=\lfloor n/2\rfloor$. The stationary distribution
$\rho_i=D_i/\sum_vD_v$ is reversible, with $\max_i\rho_i=O(1/n)$
and $\rho_i=\Omega(1/n)$ for $i\le m$. Indeed
$D_i=b_i-a_i\le1$, $b_m\ge e^{-1}$ and $a_1\le d_n+1/n$.
Each transition to any other rank at most $m$ has probability at least
$1/(3n)$ as in Section~\ref{sec:prob}. Also
\[
 \operatorname{tr}(\Pi^q)\le\operatorname{tr}(\Pi^2)=O(1),\qquad q\ge2.
\]
Conjugating $\Pi$ by the diagonal matrix with entries $\sqrt{\rho_i}$
gives a real symmetric matrix by $\rho_i \Pi_{iv}=\rho_v \Pi_{vi}$.
To see orthogonal diagonalizability, a maximum of the real quadratic
form on the unit sphere is an eigenvector by differentiation along
each tangent direction. Its orthogonal complement is invariant by
symmetry, so induction supplies a real orthonormal eigenbasis.
Evaluating an eigenvector of $\Pi$ at
a coordinate of greatest modulus bounds their moduli by one.
Hence each $q$th power is at most the square. In the trace of $\Pi^2$, pairs of low ranks contribute
at most $O(\sum_{v\le m}v a_v^2)=O(1)$ since $v a_v\le1$ and
$\sum_v a_v=1$. For a pair with at least one rank above $m$, both
transition probabilities are $O(1/n)$ by summing both denominators up to the larger rank $v$ to get at least $(v-1)a_v$.

Start each test independently and uniformly in the first
$\lfloor n/4\rfloor$ ranks. At every time this chain has distribution at
most a constant times $\rho$, entrywise. In $4H$ positions its probability
of meeting a fixed forbidden set of size $b$ is $O(Hb/n)$. The probability
of a repeated vertex is $O(H^2/n)$, by summing
$O(\sum_i\rho_i(\Pi^q)_{ii})=O(1/n)$ over all pairs of times at
distance $q\ge1$. These estimates apply conditionally on the entire past
of earlier tests, by coupling a new path to the chain up to its first hit.
Keep all visited vertices forbidden for future tests, including vertices
of failed paths. The root is forbidden throughout. In $11R$ tests the
forbidden set has size $O(RH)$, so the probability of any such hit or
self-intersection in one new test is $O(RH^2/n)=O(\varepsilon^2)$.

Use the first $10R$ tests to grow disjoint directed paths with vertices
numbered $0,\ldots,4H-1$ along each path. Retain a path if it finishes
without collision and contains at least $c_1H$ middle ranks
$(\lfloor n/4\rfloor,m]$ in its first $H$ positions and at least
$c_1H$ middle ranks on \emph{each} parity in positions $[2H,3H)$.
Here $c_1>0$ is sufficiently small. Each middle-rank test on the auxiliary
chain after time zero has conditional probability bounded below by a
constant. Coupling to independent uniform draws and applying Chernoff to
the three position sets bounds the count failures by $e^{-\Omega(H)}$.
Choose $\varepsilon$ small enough that each path succeeds with conditional
probability at least $1/2$. Except with probability $e^{-\Omega(R)}$,
there are at least $R$ successes by the same coupling. Fix the first $R$
as spines.

\subsection{Counting entries without assuming independent subtrees}
Given the full successor graph and spines, define the basin of each spine
to consist of vertices of rank at most $\lfloor n/4\rfloor$ outside the
spines whose path first meets the union of the spines within $H$ steps,
at a position in $[0,H)$ on that spine, without first reaching the root.
These paths are simple until the first hit. Paths to different spines
cannot intersect before their hits, since the successor is unique.

In the last $R$ tests expose at most $H$ steps each. Count a success only
when the first hit of the forbidden set is a step into the first $H$
positions of a spine not yet credited in these tests. Do not count starts
in the forbidden set. Until $R/2$ spines have been credited, there are
at least $c_1RH/2$ available middle ranks there. At each step conditional
on survival, the fresh transition has probability at least $c_1 RH/(6n)$
of hitting one. The probability of surviving to make each given step,
conditional on earlier tests, is at least $1/2$ by the preceding collision
bound. Summing the disjoint first-hit probabilities gives success probability
at least $c_1 RH^2/(12n)$, bounded below by a positive constant. Thus for
some fixed $0<\delta<1/4$, at least $\delta R$ distinct spines are
credited except with probability $e^{-\Omega(R)}$. This follows by the
binomial lower coupling, using artificial successes after reaching $R/2$.

Now condition on the full graph and the first $10R$ tests. The last $R$
starting vertices are independent uniform samples from the low ranks.
Basins smaller than $\delta n/(100R)$ have union of size at most
$\delta n/100$. By Chernoff the chance of at least $\delta R/2$ samples
there is $e^{-\Omega(R)}$. If fewer than $\delta R/2$ basins were large,
the previous success count would require at least this many samples in
small basins. Combining the two estimates proves that, with the asserted
error, at least $\delta R/2$ basins are large.

Take $M_{\rm pre}=\lfloor\delta R/2\rfloor$ large basins with their spines and the
paths to them. These reservoirs are disjoint. In each keep the more frequent parity of distance to position $2H$, hence at least half the entries. Positions $H$ through
$2H-1$ give the common interval. Middle ranks in $[2H,3H)$ give both
colors of exits. The number of vertices on the path to any such exit
is determined modulo two by the retained entry parity and the exit
position, and lies in $[H,4H]$. The auxiliary starts in the small-basin bound were chosen
independently of the entire graph. We have bounded the event of too
few credits separately, without conditioning on the credit count in
that bound. Finally condition all successors to reach
the chosen root. The integrated conditioning factor is at most $5n$ by
Section~\ref{sec:prob}. This uses only the graph, potentials and auxiliary start
samples. The nontight slacks have not been observed.

For clarity, these preliminary $M_{\rm pre}$ reservoirs are constructed without
observing the row labels. Conditional on the tree and the root, the row
labels apart from the removed row are a uniform bijection to the nonroot
vertices by Section~\ref{sec:prob}. The root is already avoided. For each nonroot
vertex $v$ of a preliminary reservoir give it weight $w_v=1$ on the spine
and otherwise the fraction of retained entries of that reservoir whose
path to the spine passes through $v$. Give all other vertices weight zero.
Thus $0\le w_v\le1$ and $\sum_v w_v\le5HM_{\rm pre}$.
If $B$ is the random set of vertices assigned forbidden row labels,
\[
 \E \exp\!\left(\sum_{v\in B}w_v\right)
 \le\left(1+\frac{(e-1)5HM_{\rm pre}}{n-1}\right)^{\sqrt n}
 \le\exp(O(M_{\rm pre}/\sqrt R)).
\]
Indeed the mean product for sampling without replacement is at most the
corresponding power of the arithmetic mean by the elementary symmetric
mean inequality, and $e^w\le1+(e-1)w$ on $[0,1]$.
Except with probability at most $e^{-M_{\rm pre}/8}$, the sum is below $M_{\rm pre}/4$.
Discard each reservoir of forbidden weight at least $1/2$. In every other
one the spine is untouched and at least half the retained entries have
clean paths by the union bound. Use only clean paths, and keep exactly
$R'=\lfloor\delta R/4\rfloor$ surviving reservoirs. Thus all entries
and exits used below avoid the prescribed set.

\subsection{The directed graphs}
Write $M=R'$. Each ordered pair of distinct reservoirs and each source color
has at least $c_2 Hn/R$ possible chords $y\to x$, for an absolute $c_2>0$.
Here $y$ is a middle-rank exit, $x$ a low-rank entry. These are nontight
since the successor of $y$ lies on its own spine. In the row $i$ assigned
to $y$, we have $u_i\ge d_y\ge d_x$. Conditional on the tree, row labels,
potentials, all $u_i$ and auxiliary samples, the chord slacks are independent
rate-one exponentials by Section~\ref{sec:prob}. The cell sets for all ordered pairs
and colors are disjoint. The chance of at least one chord of slack at most
$a$ is at least $1-\exp(-c_2 C/R)$. Choose an absolute $D$ sufficiently
large for the bounds below and then $C$ sufficiently large that this
probability is at least $D/M$ for large $n$. Thin the successful events
independently to that probability, choosing one qualifying chord per retained
event. All sampling here can be auxiliary. With a fixed order on the
qualifying cells take the earliest one. The disjoint cell families
make the two graph laws products conditional on the structural data.
This gives the asserted two graphs. Their arc counts are $O(M)$ except
with probability $e^{-\Omega(M)}$ by Chernoff.

A directed simple cycle in these graphs gives a switch. At each visited
reservoir follow its incoming entry up to its outgoing exit and take the
represented chord. The paths belong to disjoint reservoirs, so this is a
single simple cycle, with parity equal to the sum of its exit colors modulo
two. Each graph arc contributes at most $a$ to excess. Its parity can be
chosen when selecting an arc if the needed color is present.

Set $b=\lfloor M/100\rfloor$. In each graph every ordered pair of disjoint
$b$-sets has an arc from the first to the second, except with probability
at most $2\cdot 4^M\exp(-Db^2/M)=e^{-\Omega(M)}$ for a large enough
$D$, counting both graphs. In what follows impose this property.

\subsection{Long trials with private intervals}
In any mask of at least $M/3$ vertices, use depth-first search in the
even-color graph induced on the mask. Keep a stack forming a directed
path, pushing an unvisited out-neighbor of its top if possible, otherwise
popping the top permanently. Start at an unvisited vertex if the stack
empties. No popped vertex has an arc to an unvisited vertex.
When $b$ vertices have been popped, fewer than $b$ are unvisited.
The stack therefore contains at least $M/3-2b$ vertices. An arc of either
prescribed color from the last $b$ to the first $b$ closes a directed
cycle with at least $M/3-4b>M/4$ vertices. This supplies either prescribed
parity. Make all these choices deterministically given the mask and graphs.

Draw $T=\lfloor e^{c_3M}\rfloor$ independent masks with fair independent
membership bits. A mask is too small with probability $e^{-\Omega(M)}$.
Given any first successful mask and its chosen cycle, a second mask misses
at least $M/16$ vertices of that cycle except with probability
$e^{-\Omega(M)}$, by Chernoff. Union over both parities and ordered pairs
works for a sufficiently small absolute $c_3>0$. For any set of
$h\le\lfloor\log M\rfloor$ specified reservoirs, the number of masks missing
it is binomial with mean $T2^{-h}$. A lower-tail bound
$\exp(-T2^{-h}/8)$ pays even for a union over $2^M$ sets in this range.
Thus suitable masks exist, with each cycle private on at least $M/16$
whole common intervals relative to each other trial. Here and below all
auxiliary random choices only establish existence.

\subsection{Disjoint switches}
Every induced subset of at least $M/2$ vertices contains a directed cycle
of length at most $C_4\log M$ in the even-color graph. To see this,
repeatedly remove a nonempty set of size at most $b$ with fewer than
twice its size in external out-neighbors or in external in-neighbors
in the current graph. If the number removed reaches $2b$, at that
first time it is at most $3b$. At least $b$ deleted vertices were removed
for the same direction, and their combined neighborhood in that direction
among the survivors has size at most $6b$. There remain at least
$M/2-3b-6b>b$ survivors outside this neighborhood, violating the
ordered-pair property. Hence the terminal graph has at least $M/2-2b$
vertices. Both forward and backward balls double until reaching $b$.
An arc between disjoint such balls, or a common vertex, gives diameter
$O(\log M)$. An outgoing edge and a shortest return give the stated cycle.

Greedily remove these cycles until they cover at least $M/2$ vertices.
Except with probability $e^{-\Omega(M)}$, fewer than $M/4$ of these
vertices lie on cycles shorter than $r=\lfloor\log M/(10\log(D+1))\rfloor$.
Indeed the expected number of simple cycles of lengths $2$ through $r$
before any graph conditioning is at most $\sum_{q=2}^r D^q/q\le M^{1/5}$
for large $M$. For $s=\lceil M/(4r)\rceil$, the expected number of
unordered families of $s$ disjoint such cycles is at most
$M^{s/5}/s!=e^{-\Omega(M)}$ by independence on disjoint vertices.
This precludes any such family except with the stated probability.
The retained cycles have lengths between $r$ and $C_4\log M$ and cover
at least $M/4$ vertices. They yield the claimed disjoint even switches.
Their aggregate excess is at most $Ma\le Ra$. This completes the packing
lemma. \hfill$\square$

\paragraph{Support of the trials.}
Take $W$ to be the union of the spines of the $M$ retained reservoirs and
the paths from all entries chosen as chord heads in the two graphs to their
spines. There are $O(R)$ chosen chords, so $|W|=\Theta(RH)$. Every trial has
support in $W$, contains $\Omega(RH)$ points, and has $\Omega(RH)$ points
outside each other trial's support. Avoiding the reservoirs of a set of
$h$ points fixes all those points. On $W$ the tree paths form a directed
forest toward the spine ends. Its number of leaves is at most $M$ plus
the number of chosen chords, hence $O(R)$. The sum of the positive excesses
of the indegrees above one is at most the number of leaves, since each
vertex has outdegree at most one. Discard all but one incoming edge at
each merge. Put in an exceptional set the tails of the discarded edges,
the spine ends, and every selected chord tail. Outside this set of $O(R)$
points the tree successor is an injection into $W$ with no fixed point,
and every trial either follows it or fixes the point.

\paragraph{Numerical constants.}
For all sufficiently large $n$, one admissible choice is
\[
\begin{gathered}
 \varepsilon=10^{-3},\qquad c_1=10^{-3},\qquad \delta=10^{-12},
 \qquad c_2=10^{-18},\\
 D=10^7,\qquad C=10^{39},\qquad c_3=10^{-5},\qquad c=10^{-21}.
\end{gathered}
\]
In particular the failure probability can be taken at most
$n^3\exp(-10^{-21}R)+\exp(-n^{1/10})$, and there are at least
$\exp(10^{-21}R)$ single-switch trials per parity.

We now check the slack in these choices. The exponential moment
bounds for $G$ and $d_n$ give combined error at most $e^{-n^{1/10}}$
eventually. For $i\le m$, $D_i\ge1/4$, so $\rho_i\le10/n$ everywhere
and the initial distribution is at most $20\rho$. The trace bound is at
most $100$, using $P_{iv},P_{vi}\le4/n$ for high-rank pairs with at
least one rank above $m$. For $v=\max(i,j)>m$, both denominators are at least $(v-1)a_v$ by summing the terms up to rank $v$. The forbidden set has size at most $50RH$.
For example the low-rank part of the trace is bounded by
$32\sum_v v a_v^2\le32$, and the other part by 16.
Each of the at most $4H$ positions costs at most $200(50RH)/n$ for a
hit. Each of fewer than $8H^2$ pairs of positions costs at most
$20\cdot10\cdot100/n$ for a repeat, using zero diagonal at distance one.
The total is at most $200000RH^2/n\le0.2$. A middle rank has conditional probability at least $1/20$
as a class. Each of the three position sets has at least $H/3$ tests
after time zero, giving count failure at most $3e^{-H/500}$.
The first $10R$ attempts then miss their target with probability at most
$e^{-R/4}$. In the final $R$ tests the conditional lower bound is at least
$c_1\varepsilon^2/48>2\cdot10^{-11}$. The probability of fewer than $\delta R$
credits is at most $e^{-2\cdot10^{-12}R}$. The tiny-basins sample has success
parameter at most $\delta/20$, so its upper tail at $\delta R/2$ is at
most $(e/10)^{\delta R/2}$. The conditioning factor is at most $5n$.
We have $M\ge10^{-13}R$ eventually. After parity and forbidden-row
selection each reservoir retains at least $\delta n/(400R)$ entries,
so $c_1\delta/400>c_2$.
For large $n$, $c_2 C/R<1$ and
$1-e^{-c_2 C/R}\ge c_2 C/(2R)=5\cdot10^{20}/R>D/M$.
The filter failure $e^{-M_{\rm pre}/8}$ is also absorbed.

For the graphs, each arc count exceeds $2DM$ with probability at most
$e^{-M}$, and $b\ge M/110$ gives ordered-pair failure at most $2e^{-M}$.
For the disjoint cycles, the short-cycle family bound above is at most
$\exp(-s\log M/2)\le e^{-M}$ eventually. For the single switches,
the mask and private-vertex lower tails are each at most $e^{-M/100}$
by the binomial lower-tail bound, which suffices for $2T^2$ tests.
The masks may thus be fixed by existence. Finally
$\log T\ge10^{-6}M$. These estimates give the displayed constants,
with the union of the graph and exploration errors absorbed by the
first probability term.

\subsection{A second packing avoiding the first}
\label{sec:auxiliary-packing}
Use the same rectangular tree, with the same distinguished row as for the
first packing. Paths in this statement follow tree successors. Set
\[
 R_{\mathrm{aux}}=\lfloor L^{2.62}\rfloor,\qquad
 H_{\mathrm{aux}}=\left\lfloor\varepsilon
 \sqrt{n/R_{\mathrm{aux}}}\right\rfloor,\qquad
 a_{\mathrm{aux}}=C/(nH_{\mathrm{aux}}).
\]
Take a fixed forbidden set $F$ of at most $\sqrt n/L^{1.1}$ rows, independent
of the matrix. Fix any constant $B$. With failure probability
$\exp(-\Omega(R_{\mathrm{aux}}))+\exp(-\Omega(n^{1/10}))$,
the following holds simultaneously for every family of at most $BL$
successor paths whose union has at most $B\sqrt{nL}$ vertices.
There are disjoint even switches avoiding both the union and $F$,
numbering $\Theta(R_{\mathrm{aux}}/\ell)$. Each consists of
$\Theta(\ell)$ tight paths of lengths between $H_{\mathrm{aux}}$ and
$4H_{\mathrm{aux}}$ in vertices, joined by chords of slack at most
$a_{\mathrm{aux}}$. In particular each switch has excess
$O(\ell L^{1.31}/n^{3/2})$. The union $Y$ of the common intervals
of their traversed reservoirs has size $\Theta(\sqrt n L^{1.31})$.
Any $O(\ell)$ requests for vertices of $Y$ can thus be met by taking
the switches containing them, counting repeated switches only once.
Their combined excess is $O(\ell^2 L^{1.31}/n^{3/2})$.

\paragraph{Proof.}
Condition on the good potentials from the packing lemma. For each root
$j$ we use its independent successor experiment before conditioning on a tree.
The row labels other than the distinguished row can first be assigned by a
uniform bijection to the vertices other than $j$, independently of the
successors. This is valid because in a rooted tree each such vertex is the
tail of its own parent edge, and those edges receive uniform row labels
by Section~\ref{sec:prob}. Thus the vertex set corresponding to $F$ may be forbidden
from the outset. This replaces the later filtering by forbidden row
labels in the packing lemma. Keep the first $\lfloor\delta R/4\rfloor$
large reservoirs there after the entry parity choice. Equally, prescribed
column labels can be excluded by conditioning on their potential ranks.

Specify the other paths by starting ranks and numbers of steps, each at
most $n$. Expose their union first, reusing previously revealed successors.
Discard specifications that cannot be realized or exceed the stated size.
For each remaining exposure the unobserved successors are still independent,
since only requested coordinates were inspected. Forbid the entire exposed
union. In the exploration of the packing lemma with $R=R_{\mathrm{aux}}$
and $H=H_{\mathrm{aux}}$, the extra forbidden set has size
$O_B(\sqrt{nL})=o(RH)$. Its additional hit probability in any one test
is $O_B(H\sqrt{nL}/n)=o(1)$ by the same reversible chain bound.
All earlier estimates for successful spines therefore hold with the same
fixed margins for large $n$, with the same $\varepsilon$. In
defining a basin additionally exclude starts and routes meeting the extra
forbidden set. Each successful first hit in the entry tests still witnesses
membership in the corresponding basin, and the conditional count for small
basins is unchanged.

For this fixed specification no chord variables have yet been inspected.
For each root first integrate this uniform exploration error over the
permitted initial exposures. Only then divide by $q_j$ for that root
and sum with weights $a_j$, at a total cost at most $5n$ times
the uniform error. There is no lower bound needed on the
conditional probability of reaching the root after an exposure.
Apply the independent chord construction of the
packing lemma, followed by its disjoint collection of short directed
cycles. The argument is for a fixed specification even if the eventual
choice of paths depends on chord values. In particular, the probability of
a realizable specification failing to admit the required collection,
averaged over roots, is at most $n^{O(1)}e^{-\Omega(R)}$ on good
potentials. The number of specifications is at most
$(1+n(n+1))^{\lceil BL\rceil}=\exp(O_B(L^2))$. A union bound absorbs
this factor. The exceptional probability for the potentials is paid only
once. Each traversed reservoir contributes its own $H$-vertex interval,
which gives the stated size of $Y$. \hfill$\square$

\section{A character calculation with prescribed points}\label{sec:anchored-section}
\sub{Random conjugation with fixed anchors}\label{sec:anchored-hook}
The next section will randomize the order inside pieces of a switch.
The attachment points must remain fixed. The calculation below gives
a one-cycle probability with relative error $o(1)$ whenever parity
permits success, even with those points fixed.

\lbl{Anchored conjugation lemma.}
Let $d=p+r\le n$ with $p\ge n^{0.4}$. Mark $r$ of the $d$ points as
anchors. Let $\alpha,\beta$ be fixed permutations of these points,
each with at most $b$ cycles including singletons, where
$r+b\le(\log n)^C$ for a fixed $C$. Suppose $\beta$ sends every
anchor to an unmarked point. For a uniform permutation $g$ of the
unmarked points, extended by the identity on the anchors,
\[
 \PP(\alpha g\beta g^{-1}\text{ is one cycle})
 =\frac{1+(-1)^{d-1}\operatorname{sgn}(\alpha)
 \operatorname{sgn}(\beta)+o(1)}{d}.
\]
The error is uniform subject to the stated bounds. This includes $r=0$.

\lbl{Proof.}
Use the orthogonal action of each permutation $\rho$ on
$\mathbb R^d$, sending $e_i$ to $e_{\rho(i)}$. Put
$E=\mathbf 1^\perp$. Each cycle of length $a$ contributes
$1-z^a$ to $\det(I-z\rho)$, by the determinant expansion on that cycle.
On $E$ we divide by $1-z$, removing the invariant constant vector.
Evaluating at $z=1$ gives
\[
 d\,\mathbf 1_{\{\rho\text{ is one cycle}\}}
 =\det(I-\rho|_E)
 =\sum_{j=0}^{d-1}(-1)^j\operatorname{tr}
   \left(\bigwedge^j(\rho|_E)\right).
\]
Indeed the exterior power has as its entries the minors of order $j$
by multilinearity in an ordered wedge basis. Its trace sums the
principal minors, which are the coefficients of $(-z)^j$.

\paragraph{Averaging over the unmarked labels.}
Split $E=X\oplus Y$ orthogonally, with $X$ the zero-sum space on
unmarked points extended by zeros. The vectors in $Y$ are constant
on the unmarked points, so $Y$ has dimension $r$ and is fixed
pointwise by every $g$.

We prove that every operator on $\bigwedge^k X$ commuting with all $g$
is scalar. This holds immediately for $k=0$. For $1\le k<p$, first
consider a commuting operator on $\bigwedge^k\mathbb R^p$ for the full
permutation action on the unmarked points. Its entries have indices
$A,B$ that are $k$-subsets, with the wedge factors in increasing order.
If $|A\setminus B|\ge2$, transposing two points of $A\setminus B$
negates the row basis vector and fixes the column basis vector. The
entry is zero. For each of the two remaining values of
$|A\setminus B|$, transitivity on pairs determines all entries up to
signs from one entry. Thus the space of commuting operators has
dimension at most two. The identity and orthogonal projection onto
$\bigwedge^k X$ are independent commuting operators, since the projection
has nonzero image and kernel. They span. Extending a commuting operator
on $\bigwedge^k X$ by zero on its orthogonal complement proves the claim.

For different $k$ there are no nonzero maps intertwining these actions.
For such a map $T$, both $T^\top T$ and $TT^\top$ would be
nonzero scalar identities by the preceding result. This forces
equivalence of the two actions. But a transposition has a single
negative eigenvalue on $X$, and hence has normalized trace
$1-2k/(p-1)$ on $\bigwedge^k X$ by counting the wedges containing
that eigenvector. These traces distinguish the indices.

For $0\le k<p$, $0\le l\le r$, use the block
$\bigwedge^kX\otimes\bigwedge^lY$ in exterior degree $k+l$, always
placing $X$ coordinates first. Write $A^\rho_{kl}$ for the partial
trace over $\bigwedge^k X$ of the diagonal block of
$\bigwedge^{k+l}(\rho|_E)$. In orthonormal wedge bases this sums entries
with the same $k$-set on each side, leaving two $l$-sets as matrix
indices. Averaging the conjugated exterior action of $\beta$ gives a
commuting operator. Its off-diagonal blocks vanish by the preceding
intertwiner argument applied to each pair of $Y$ coordinates. On a
diagonal block each such coordinate pair gives a scalar matrix on
$\bigwedge^k X$. Its trace is preserved by conjugation, so the averaged
block is identity on the first factor times
$A^\beta_{kl}/\binom{p-1}{k}$ on the second. Multiply by the exterior
action of $\alpha$ and trace to obtain
\[
 d\,\PP(\alpha g\beta g^{-1}\text{ is one cycle})=
 \sum_{k,l}(-1)^{k+l}
 \frac{\operatorname{tr}(A^\alpha_{kl}A^\beta_{kl})}{\binom{p-1}{k}}.
 \tag{H}
\]

\paragraph{A bound on the partial traces.}
Use subscripts $X,Y$ for blocks of $\rho|_E$. As formal power series,
\[
 \sum_k z^k A^\rho_{kl}
 =\det(I+z\rho_{XX})\,
 \bigwedge^l\!\left(\rho_{YY}
      -z\rho_{YX}(I+z\rho_{XX})^{-1}\rho_{XY}\right).
\]
For any two $l$-sets of $Y$ coordinates, take the indicated rows and
columns together with all $X$ rows and columns of
\[
 \begin{pmatrix}I+z\rho_{XX}&z\rho_{XY}\\
                 \rho_{YX}&\rho_{YY}\end{pmatrix}.
\]
Expanding its minor on the identity entries leaves the same retained
$X$-set on both sides, so the row and column signs cancel and each
retained $X$ row contributes one power of $z$. This yields the entry
on the left. Eliminating the lower left block gives the entry on the
right, since the upper left block has invertible constant term.

Let $W$ be the unmarked square submatrix of the original permutation
matrix and $u$ its unit constant vector. By the cofactor formula in
an orthonormal basis ending with $u$,
\[
 \det(I+z\rho_{XX})=\det(I+zW)\,u^\top(I+zW)^{-1}u.
\]
The first factor is a product of at most $b$ binomials $1-(-z)^a$,
one per intact cycle. The remaining paths give triangular blocks
with unit diagonal in $I+zW$. Every coefficient of the second factor
has absolute value at most one, by the geometric series and
$\|W\|\le1$. Thus every coefficient of the product through degree
$k$ is bounded by $D_k=\min(2^b,(1+b)^k)$. Indeed it suffices to
count subsets of at most $k$ of the binomials. Such a subset can be
encoded by its increasing indices padded to length $k$ with zeros.

The matrix in parentheses in the power series identity has each
coefficient of norm at most one, since each is a signed product of
blocks of contractions. For $\beta$ its constant coefficient has
norm at most $3r/p$. In fact a unit vector of $Y$ has constant
unmarked coordinate of absolute value at most $\sqrt r/p$ by its zero
sum and Cauchy--Schwarz. The marked-to-marked block of $\beta$ is zero.
In the pairing of two such unit vectors under $\beta$, each cross term
therefore costs at most $\sqrt r\,(\sqrt r/p)=r/p$, since there are at
most $r$ marked coordinates. The unmarked-to-unmarked term costs at
most $p(\sqrt r/p)^2=r/p$.

Realize the exterior power by the isometric embedding into alternating
tensors, taking the signed sum over permutations of the $l$ basis
factors divided by $\sqrt{l!}$. Applying the same operator to all factors
restricts to its exterior power there. For the coefficient of $z^k$
there are $\binom{k+l}{k}$ ordered allocations of total degree at most
$k$ to the $l$ tensor factors, with the remaining degree taken by the
determinant. At least $(l-k)_+$ factors have degree zero. The triangle
inequality and multiplication of tensor norms give
\[
 \|A^\rho_{kl}\|\le D_k\binom{k+l}{k}\,a_\rho^{(l-k)_+},
 \qquad a_\alpha=1,\qquad a_\beta=3r/p,
\]
with exponent zero giving factor one.

\paragraph{Uniform summation and the complementary degrees.}
The absolute trace of a product is bounded by the product of norms
times the dimension $\binom rl$, by summing diagonal entries.
For $k=0$, the terms with $l>0$ have sum of absolute values at most
$(1+3r/p)^r-1=o(1)$. For $1\le k\le\sqrt p$ put $v=(l-k)_+$.
Use $\binom{k+l}k^2\le 4^{k+l}\le16^k4^v$ and
$\binom rl\le(1+r)^{k+v}$. Since
$\binom{p-1}{k}\ge((p-1)/k)^k$ by the product formula, the absolute
sum over $l$ for this $k$ is at most
\[
 \left(\frac{16(1+b)^2(1+r)\sqrt p}{p-1}\right)^k
 \left(k+1+\sum_{v\ge1}(12r(1+r)/p)^v\right).
\]
Both geometric bases tend to zero uniformly, so the sum over this range
is $o(1)$. For $\sqrt p<k\le(p-1)/2$, the numerator summed over $l$
is at most $2^{r+2b}d^{2r}$ by $\binom{k+l}k\le d^l$.
Its logarithm is polylogarithmic in $n$, while the denominator is
at least $2^k$. This range also contributes $o(1)$.

For the other half of the sum use signed complementation in the
oriented wedge basis of $E$. It gives an isometry $*$ from degree
$j$ to degree $d-1-j$ with $v\wedge *w=\langle v,w\rangle$
times the unit volume element. For an orthogonal $U$ on $E$, applying
$U$ to this equality multiplies the volume element by $\det U$ and
preserves the inner product. Hence
$*(\bigwedge^jU)=(\det U)(\bigwedge^{d-1-j}U)*$.
This isometry carries the $(k,l)$ block onto $(p-1-k,r-l)$.
Apply it to $U=(\alpha g\beta g^{-1})|_E$ \emph{before} averaging.
The two diagonal block traces differ only by the fixed factor
$\operatorname{sgn}(\alpha)\operatorname{sgn}(\beta)$, so their
averages have equal absolute values in (H).
Only the degree-zero and top-degree terms remain, giving respectively
one and $(-1)^{d-1}\operatorname{sgn}(\alpha)\operatorname{sgn}(\beta)$.
This proves the lemma. \hfill$\square$

\setcounter{equation}{10}
\section{Joining a family of overlapping switches}
\label{sec:joining-families}
Two switches can share long pieces of a path. In particular they can
both leave the same short cycle in the product. This correlation gives
a nonvanishing excess in the second moment. We will calculate the excess
and show that observing the potential short cycles through any fixed
length cancels the corresponding terms, leaving a uniformly small tail.

\subsection{Statement and hypotheses}
Let $W$ have $m\asymp\sqrt{nL}$ points. The proof works throughout
$n^{0.45}\le m\le n^{0.65}$. A polylogarithmic bound means $L^{O(1)}$
with a fixed exponent. Let $Q$ be uniform on a fixed cycle type on $W$
with $b\le L^5$ cycles of lengths $l_1,\ldots,l_b$. Suppose the type satisfies
\begin{equation}
 \sum_{j=1}^b \exp(-\epsilon l_j)=o(1)
 \quad\text{for every fixed }\epsilon>0.
 \label{eq:profile-regularity}
\end{equation}
In particular its minimum length tends to infinity. Minimum length
divided by $\log L$ tending to infinity suffices.

\paragraph{Joining lemma.}
Consider a deterministic family $\mathcal T$ of at least $n^2$ permutations
$\sigma_i$ of $W$, called trials. Write $S_i$ for their supports.
The family may depend on the cycle type. The family and all data
in the following hypotheses are fixed before the uniform draw
\emph{within} that type. Require these properties.
\begin{enumerate}
\item Each $\sigma_i$ has sign $(-1)^{b-1}$ and at most
polylogarithmically many cycles on its support. For an absolute $\delta>0$,
$|S_i|\ge\delta m$ and $|S_i\setminus S_j|\ge\delta m$ for
all ordered pairs $i\ne j$.
\item Outside a set $E\subset W$ of polylogarithmic size,
every trial uses either the identity or the same successor. More
precisely there is an injection $f:W\setminus E\to W$ with
$f(x)\ne x$ and $\sigma_i(x)\in\{x,f(x)\}$ for all $x\notin E$.
\item For each fixed $h$, some $\eta_h>0$ independent of $n$ satisfies
the following condition for all sufficiently large $n$. Any $h$ points
of $W$ are simultaneously fixed by at least $\eta_h|\mathcal T|$
trials.
\end{enumerate}
Then
\begin{equation}
 \PP\{Q\sigma_i\text{ is one cycle for some }i\in\mathcal T\}=1-o(1).
 \label{eq:joining-conclusion}
\end{equation}
This holds for every sequence satisfying the hypotheses. The last
condition can be weakened to all but $o(m^h)$ ordered $h$-tuples for
each fixed $h$.

\paragraph{Getting the type from a projection.}
Suppose $P$ is uniform on $N\sim n$ points conditional on all cycles
having length at least $s$, where $s=o(n)$, and $W$ is fixed with
$ms/N\to\infty$. Then with probability tending to one every cycle
meets $W$, the projection $P[W]$ has at most $L^5$ cycles, and its
type satisfies \eqref{eq:profile-regularity} in probability. Here
$P[W]$ denotes first return to $W$, or equivalently erasing all other
points from the cyclic orders. Relabeling $W$ preserves the law and
the event that every cycle meets $W$. Conditional on its type, $P[W]$
is therefore uniform within that type, even when we additionally
condition on this event.

Indeed let $p_j$ be the probability of the same length restriction on
$j$ points. We have $p_0=1$, $p_j=0$ for $0<j<s$, and
$j p_j=\sum_{a=0}^{j-s}p_a$ for $j\ge s$ by exposing the cycle of
one point. For $s\le j<2s$ we have $p_j=1/j$. For $j\ge2s$, applying
the inductive bounds to the sum gives lower and upper numerators
$1+(j-2s+1)/(2s)$ and $1+(j-2s+1)/s$, proving
$1/(2s)\le p_j\le1/s$ for all $j\ge s$.
The expected number of cycles of length $k\ge s$ under the restriction
is $p_{N-k}/(k p_N)$ by counting the $(k-1)!$ possible cyclic orders
on each $k$-set and imposing the condition on the remainder.
For its intersection
size $B$ with $W$, the hypergeometric law gives
$\E e^{-\epsilon B}\le\exp[-(1-e^{-\epsilon})km/N]$ by the elementary
symmetric mean inequality applied to the exponential weights. Thus the
expected sum of these weights over all cycles, including missing cycles
with weight one, is at most
\[
 2\sum_{k\ge s} k^{-1}e^{-c_\epsilon km/N}
 +\frac{2s}{N}e^{-c_\epsilon m}=o(1),
 \qquad c_\epsilon=1-e^{-\epsilon}.
\]
The last term allows $N-k=0$. The series without the leading factor
two is at most $e^{-c_\epsilon sm/N}/[s(1-e^{-c_\epsilon m/N})]$,
which tends to zero. The expected cycle count is $O(L)$ by the same
counting formula. Markov proves the claims for fixed $\epsilon$.

To make the order of the limits precise, choose increasing thresholds
$n_j$ so that, for $n\ge n_j$, the probability that the weighted sum at
$\epsilon=1/j$ exceeds $1/j$ is at most $1/j$. Take the largest eligible
$j$ at each $n$, with thresholds chosen to diverge. Every deterministic
sequence from these good events satisfies \eqref{eq:profile-regularity}
by monotonicity in $\epsilon$. These events are invariant under relabeling
$W$. Thus a bound tending to zero for every such sequence of types and
allowed families suffices for the random type as well. Otherwise one
could extract a sequence of good types and families with failure bounded
away from zero along a subsequence. If $W$ meets all cycles then
$P\sigma_i$ is one cycle precisely when $P[W]\sigma_i$ is one cycle
for switches supported on $W$, by following the unaltered portions of
the cycles.

\subsection{Counting a finite set of prescribed arrows}
First, prescribe $r$ arrows of a partial bijection of $Q$. For fixed $r$
any closed cycle in the prescription is impossible for large $n$.
Otherwise the probability is $(1+o(1))m^{-r}$ uniformly. Label the slots
of the given cycles by a uniformly random bijection. Each permutation
of this type has equally many preimages, allowing cyclic rotations and
permutations among cycles of equal length. If there are $v$ nontrivial
directed paths, the $r+v$ prescribed vertices must be placed
in consecutive slots along the paths. There are at most $m^v$ choices
of initial slots and at least $(m-O_r(1))^v$ because the minimum cycle
length diverges and only boundedly many earlier slots can conflict.
Divide by $(m)_{r+v}$, where $(m)_a=m(m-1)\cdots(m-a+1)$.

Second, for any $r\le 2L^9$ we have for every fixed $\epsilon>0$
the uniform upper bound
\begin{equation}
  (1+o(1))m^{-r}e^{\epsilon r}.
  \label{eq:prescribed-arrows}
\end{equation}
Allowing prescribed closed cycles still gives $r+v$ vertices.
If $c_j$ denotes the multiplicity of $j$ in the type, a prescribed
cycle of length $j$ has at most $j c_j$ slot choices. These are bounded
by $e^{\epsilon j}$ for every $j$ with $c_j>0$ and all large $n$,
using \eqref{eq:profile-regularity} at $\epsilon/2$ and the diverging
minimum length. In detail, $c_j e^{-\epsilon j/2}=o(1)$ uniformly in
$j$, and $j\le e^{\epsilon j/2}$ for all contributing $j$ eventually.
The path starts cost at most $m^v$ choices and the full cycles
at most $e^{\epsilon r}$. The denominator is uniformly
$(1+o(1))m^{r+v}$ since $(r+v)^2/m=o(1)$.

Third, the probability of this type under a completely uniform law
is $1/\prod_j (j^{c_j} c_j!)$, by the same rotation and ordering
count. Conditioning costs a factor at most $m^b b!=\exp[O(L^6)]$.
Imposing also any fixed number $r$ of feasible prescribed arrows
costs a further $O(m^r)$ factor by the first estimate above.
Under the completely uniform law, right multiplication by any fixed
$\xi$ preserves uniformity and $\E 2^{\#\mathrm{cycles}}=m+1$.
Hence even conditional on the type and the prescription, the probability
that $Q\xi$ has more than $L^8$ cycles is bounded by
\[
 (m+1)2^{-L^8}\exp[O(L^6)]\,O(m^r).
\]
This is smaller than every inverse power of $n$, uniformly for each
fixed choice of $\xi$ and prescription. We will use this estimate for
one trial or a pair at a time.

\subsection{The local cycle observations}
Fix a positive integer $k$, held fixed while $n\to\infty$.
Observe all possible directed cycles of length $j\le k$ on distinct
points outside $E$, each step from $x$ being colored either straight
or switched according as it goes to $Q(x)$ or $Q(f(x))$. At least
one step must be switched. Cycles are taken modulo rotation and the
colors are recorded. For example, a switched singleton at $x$ prescribes
$Q(f(x))=x$. This observation concerns every choice of colors,
including choices inconsistent with the trial family. A trial
\emph{matches} a colored cycle when it makes the indicated choices on
all its vertices. A match prevents it from being a tour.

A list of distinct colored cycles is called regular if all the cycles
are vertex-disjoint and the union $V$ of their vertices is disjoint
from $f(V)$. A regular list on $h$ vertices prescribes $h$ acyclic
arrows of $Q$. In fact the target set is $V$ and switched steps have
their tails outside $V$, interrupting each cycle. A compatible list
of distinct cycles on $h$ distinct points always prescribes exactly
$h$ arrows, since their targets are exactly the $h$ points and $Q$
is a bijection. If $V\cap f(V)$ is empty, the $2h$ candidate
tails $x,f(x)$ for $x\in V$ are all distinct. Thus the arrow at each
target uniquely determines its predecessor and color. There are exactly
$h$ distinct steps, and every vertex of $V$ has at least one outgoing
step since it belongs to a listed cycle. Each has exactly one. This
forces a disjoint cycle decomposition with unique colors.
Hence for any fixed number of listed cycles the nonregular compatible
lists on $h$ points have only $O(m^{h-1})$ possibilities, by the
relation $f(x)=y$ for some two of their points. Their total probability
contribution is $o(1)$ by the slot bound.

The expected number of observed cycles is bounded for fixed $k$,
and their total number of vertices is tight. With probability $1-o(1)$
the entire observation is regular, by the same estimate for one or
two cycles at a time. Define
\[
 \Lambda_k=\sum_{j=1}^k\frac{2^j-1}{j},\qquad
 d_i=|S_i|/m,\qquad
 M_i=\sum_{j=1}^k\frac{1-(1-d_i)^j}{j}.
\]
There are $(m)_j/j$ cyclic orders of $j$ vertices and $2^j-1$ allowed
colorings per order before exclusions. The regular choices have probability
$(1+o(1))m^{-j}$ each. Counting all patterns of length $j$ therefore
contributes $(2^j-1)/j+o(1)$ to the mean. Counting only patterns matched by $i$ contributes
$[1-(1-d_i)^j]/j+o(1)$ since the rows determine their colors and
a cycle wholly outside $S_i$ contributes nothing. In these and all
fixed-order counts, excluding $E$ and excluding collisions of the
rows and their $f$-images changes the normalized counts by $o(1)$.
Indeed each excluded equality or membership in $E$ removes at most
$O((1+|E|)m^{j-1})$ labelings, by injectivity. The same estimate for
a bounded tuple of patterns uses their total number of positions
in place of $j$.

For a pair $i\ne i'$ put
\[
 a=|S_i\setminus S_{i'}|/m,\quad
 a'=|S_{i'}\setminus S_i|/m,\quad
 c=|S_i\cap S_{i'}|/m,\quad
 u=1-a-a'-c.
\]
Then $a,a'\ge\delta$. The mean contribution of patterns matched by both is
\begin{equation}
 M_{ii'}=\sum_{j=1}^k\frac{(c+u)^j-u^j}{j},
 \qquad
 \exp(M_{ii'}^{\infty})=\frac{a+a'+c}{a+a'},
 \label{eq:overlapfactor}
\end{equation}
up to $o(1)$ in the finite count, where the superscript means the sum
continued to infinity. The common colors can only occur on the common
support and the untouched rows, with at least one on the common
support.

\subsection{Success given a few prescribed cycles}
Let $X_i$ be the indicator that $Q\sigma_i$ is one cycle and
$w_i=2/(m d_i)$. For a regular list $\omega$ of fixed total size $h$
let $B_\omega$ mean that all its cycles are observed. Other observations
are still allowed. We claim that, for trials matching none of these
cycles,
\begin{align}
 \E[X_i\mid B_\omega]&=(1+o(1))w_i,\label{eq:single-on-list}\\
 \E[X_iX_{i'}\mid B_\omega]&=(1+o(1))w_iw_{i'}e^{M_{ii'}^{\infty}},
 \quad i\ne i'.\label{eq:pair-on-list}
\end{align}
All errors are uniform over the trials and regular lists of bounded size.
For any feasible prescription of $h$ arrows, including those from
nonregular lists, the corresponding upper bounds are $O(1/m)$ and
$O(1/m^2)$. If a trial matches a listed cycle, its success is impossible.

\paragraph{Private intervals.}
For a pair, let $A_i=S_i\setminus S_{i'}$ and define $A_{i'}$
symmetrically. For the single-trial argument let $A_i=S_i$.
Along the cycles of $\sigma_i$, the set $A_i$ consists of
polylogarithmically many intervals and whole cycles. Indeed if
$x\in A_i\setminus E$ has $y=\sigma_i(x)=f(x)\in S_{i'}$, then the
preimage of $y$ under $\sigma_{i'}$ belongs to $E$. A preimage outside
$E$ would have to equal $x$ by injectivity, impossible. This bounds
exits by $2|E|$, since the exceptional preimages for different exits
are distinct. The number of whole cycles is bounded by hypothesis.

For the next argument allow \emph{any} feasible prescription of a fixed
number of $Q$ arrows. Remove all endpoints of the prescription from $A_i$.
Decompose what remains into maximal proper intervals and whole cycles.
Discard pieces shorter than $n^{0.34}$. There are still at most
polylogarithmically many pieces, since each removed point adds at most
one. Their retained union $D_i$ differs from $A_i$ in $o(m)$ points
because $n^{0.34}L^{O(1)}=o(m)$.
For each retained proper interval take its predecessor on the trial
cycle as a marker, and let $F_i$ be the set of markers. They are
distinct and outside $D_i$. Let $\beta_i$ consist of each retained
interval closed into a cycle with its preceding marker, and the
retained whole cycles. Extend it by the identity off $H_i=D_i\cup F_i$.
For each point in $D_i$ the preimages under $\sigma_i$ and $\beta_i$
agree. Thus $\xi_i=\sigma_i\beta_i^{-1}$ fixes $D_i$ pointwise and
$\sigma_i=\xi_i\beta_i$. In particular $\beta_i$ on $H_i$ has
polylogarithmically many cycles and sends each marker into $D_i$.

\paragraph{Randomization within private intervals.}
Choose independent uniform permutations $g_i$ of $D_i$, extended by
the identity. In the joint success probability we may replace each
$\sigma_i$ by $\xi_i g_i\beta_i g_i^{-1}$, choosing these conjugators
independently of $Q$. Indeed $g_i$ commutes with $\xi_i$ and with
the entire other trial, since the latter fixes $D_i$ pointwise.
For the product $g$ of the disjoint conjugators we thus have
$\xi_i g_i\beta_i g_i^{-1}=g\sigma_i g^{-1}$ for each trial.
For every fixed $g$, simultaneously conjugating the randomized products
back replaces $Q$ by $g^{-1}Qg$. This preserves its law under the
prescribed arrows because $g$ fixes their endpoints and the original
law on the type is conjugation invariant. In particular the argument
applies under $B_\omega$. We make no such invariance claim after
requiring that there are \emph{no other} observations. That conditioning
will be handled separately.

Only now condition on $Q$. The randomized trial cannot succeed
if $Q\xi_i$ has a cycle missing $H_i$. Otherwise project $Q\xi_i$ to
$H_i$ and multiply there by $g_i\beta_i g_i^{-1}$. Outside an event
smaller than any inverse power of $n$, $Q\xi_i$ has at most $L^8$
cycles as proved above, even given the prescribed arrows. Use the
anchored conjugation lemma (page~\pageref{sec:anchored-hook}). It states that
for a fixed permutation $\alpha$ on $H_i$ with polylogarithmically
many cycles and $\beta_i$ as here, for a uniform conjugator fixing
the markers pointwise, the one-cycle probability is
\[
 \frac{1+(-1)^{|H_i|-1}\operatorname{sgn}(\alpha)
                \operatorname{sgn}(\beta_i)+o(1)}{|H_i|}.
\]
Here $\alpha=(Q\xi_i)[H_i]$ has as many cycles as $Q\xi_i$ when
all of them meet $H_i$. There are polylogarithmically many markers,
$\beta_i$ sends them to unmarked points, and
$|D_i|\ge\delta m-o(m)\ge n^{0.4}$.
The sign term in the numerator is positive. In fact
$\operatorname{sgn}(Q\sigma_i)=(-1)^{m-b}(-1)^{b-1}=(-1)^{m-1}$,
and projection meeting every cycle multiplies the sign by
$(-1)^{m-|H_i|}$. Thus the conditional probability in the absence
of a missed cycle is $(2+o(1))/|H_i|$ outside the exceptional event.
Given $Q$, the randomized tests use independent $g_i$ and hence are
independent even if the two marker sets intersect. The exceptional
probability is $o(m^{-2})$, which gives the stated upper bounds
under arbitrary feasible finite prescriptions. To obtain the
asymptotics we still need the probability of no missed cycles.

\paragraph{Missed cycles.}
A cycle of $Q\xi_i$ missing $H_i$ is precisely a cycle of $Q\sigma_i$
missing $H_i$, since the maps agree outside $H_i$. We calculate their
absence probability under $B_\omega$, assuming neither trial matches
a listed cycle. The $h$ prescribed arrows of $Q$ specify $h$ arrows of
$Q\sigma_i$, by applying $\sigma_i^{-1}$ to their tails. These form paths
with no closed component. Indeed any closed component must lie in the
set $V$ of their targets. At $x\in V$ the trial chooses $x$ or $f(x)$
as its input to $Q$. Since all $2h$ candidate inputs are distinct, a
prescribed step is available there precisely when the trial matches
the listed color, and then it goes to the listed successor. A forced
cycle would therefore match a whole member of $\omega$.

Contract these forced paths, keeping isolated points, separately for
each trial. There are $m-h$ resulting points. A missed cycle on $j$
contracted points requires $j$ additional arrows, one from the end
of each forced path or isolated point to the start of the next.
They translate to $j$ additional $Q$ arrows, since none of these ends
has a forced outgoing step. At most
$(m-|H_i|)^j/j$ cyclic choices are possible, since each allowable
contracted point lies entirely outside $H_i$. For $j\le L^9$ the chance
of any one choice under $B_\omega$ is at most
$(1+o(1))m^{-j}e^{\epsilon(j+h)}$ by
\eqref{eq:prescribed-arrows} divided by $\PP(B_\omega)$. Infeasible
choices count zero. Taking $\epsilon>0$ so small that
$e^\epsilon(1-\delta/2)<1$, the contribution beyond any fixed cutoff
has a uniform geometric tail. For $j>L^9$ the uncontracted length is
at least $j$. Under completely uniform $Q$ the expected number of
cycles of $Q\sigma_i$ of length $l$ missing $H_i$ is
$(m-|H_i|)_l/[l(m)_l]\le (1-\delta/2)^l/l$.
The tail from $l>L^9$ is exponentially small in $L^9$ and still
vanishes after multiplication by $\exp[O(L^6)]O(m^h)$ for conditioning.
These arguments apply to both trials.

For bounded $j$, choices using a contracted nontrivial path have
$O_j(hm^{j-1})$ possibilities, so contribute $o(1)$. In the remaining
choices each point is an isolated point before the new arrows are added.
Any fixed set of $o(m)$ vertices then occurs in only $o(m^j)$ choices,
which cost $o(1)$ in probability. In particular we can exclude $E$,
$H_i\triangle A_i$ for either trial, the vertices of $\omega$, and
all coincidences of a new vertex or its $f$-image with the vertices
or images of $\omega$, using injectivity of $f$. Outside these exclusions,
a cycle of trial $i$ misses $H_i$ precisely when it has all its
vertices outside $A_i$. It has only new $Q$ arrows because its targets avoid
the prescribed list. The remaining short cycles are colored cycles
as above. An all-straight cycle is impossible by the minimum length
of $Q$.

For a single trial $A_i=S_i$, hence no such missed cycles remain at
bounded length. The tail bound proves \eqref{eq:single-on-list}.
For a pair, the means of the missed cycles of length $j$ for the
first trial, the second trial, and those common to both are respectively,
up to $o(1)$,
\[
 \frac{(1-a)^j-(1-a-c)^j}{j},\qquad
 \frac{(1-a')^j-(1-a'-c)^j}{j},\qquad
 \frac{(c+u)^j-u^j}{j}.
\]
Indeed the first trial has $m(1-a)$ rows outside its private set
before the negligible exclusions. Of these, $mc$ are switched, so
subtract the choices using only the other $m(1-a-c)$ rows. The second
trial is symmetric. A colored cycle missed by both can use only the
common and untouched rows and must use a common switched row.
Count distinct colored patterns in the union, counting each shared
pattern once. Thus we add the first two means and subtract the third.
At a fixed cutoff $J$ let $B_J$ be the sum of these main terms over
$1\le j\le J$.

For clarity, the probability of no cycle in this union up to $J$ is
$e^{-B_J}+o(1)$. Count ordered tuples of $q$ distinct candidate cycles
for fixed $q$. For regular tuples disjoint in vertices and images from
the prescribed list, the conditional probability is $(1+o(1))m^{-v}$
where $v$ is their total length. Thus choices factor to give $B_J^q+o(1)$
for the factorial moment, since collisions excluded from separate
choices cost $o(1)$ for fixed $q,J$. Nonregular tuples among these
remaining candidates with $v$ distinct points contribute $o(1)$
by the $O(m^{v-1})$ count and $O(m^{-v})$ conditional slot bound.
These factorial moments are taken for the reduced count, with the
negligible candidates deleted first. We only need their first-moment
bound to transfer the zero-count probability to the full count.
By Bonferroni, the zero-count probability lies between the odd and
even truncations of the exponential series at $-B_J$ up to $o(1)$
for each fixed truncation order. The errors of the exponential series
are uniform for bounded $B_J$, even if $B_J$ varies with $n$. Letting
the order tend to infinity after $n$ proves the assertion.

Letting $J$ tend to infinity and using the tail bound, the probability
of neither trial having a missed cycle is
\[
 \frac{a}{a+c}\frac{a'}{a'+c}\frac{a+a'+c}{a+a'}+o(1)
\]
since the three series sum to $\log((a+c)/a)$, $\log((a'+c)/a')$
and $M_{ii'}^\infty$, respectively. Multiplication by the two private
success probabilities $(2+o(1))/(am)$ and $(2+o(1))/(a'm)$ proves
\eqref{eq:pair-on-list}. This step accounts for the correlations
from the common support.

\subsection{Conditioning on the complete local observation}
Write $C_\omega$ for the event that the entire observation through
length $k$ consists of a specified regular list $\omega$ on $h$
points, still with $h$ bounded. We show
\begin{align}
 \PP(C_\omega)&=(1+o(1))m^{-h}e^{-\Lambda_k},\label{eq:exact-list}\\
 \E[X_i\mid C_\omega]&=(1+o(1))w_i e^{M_i},\label{eq:conditional-one}\\
 \E[X_iX_{i'}\mid C_\omega]&=(1+o(1))w_iw_{i'}
     \exp(M_i+M_{i'}+M_{ii'}^\infty-M_{ii'}).
 \label{eq:conditional-two}
\end{align}
The last two lines concern distinct trials surviving the observation,
meaning that they match none of the cycles in $\omega$.

The extra condition in $C_\omega$ is the absence of all further
observations. To handle this condition, for $Y=1$, $X_i$ or $X_iX_{i'}$
define the probability measure
\[
 \PP_Y(A)=\frac{\E[\mathbf 1_A Y\mid B_\omega]}{\E[Y\mid B_\omega]} .
\]
Its denominator is respectively $1$, $\Theta(m^{-1})$ or
$\Theta(m^{-2})$ by \eqref{eq:single-on-list}--\eqref{eq:pair-on-list},
uniformly in the surviving trials. Under each measure count additional
observed cycles. If a bounded ordered tuple of distinct additional
cycles gives a compatible enlarged list $\nu$, then
\[
 \PP_Y(B_\nu)
 =\frac{\PP(B_\nu)}{\PP(B_\omega)}
  \frac{\E[Y\mid B_\nu]}{\E[Y\mid B_\omega]}.
\]
If $\nu$ is regular, the probability is zero when any additional
cycle is matched by a required successful trial. Otherwise it is
$(1+o(1))m^{-v}$ for total additional length $v$. Indeed the first
ratio is $(1+o(1))m^{-v}$ by the slot count, and the second is
$1+o(1)$ because the leading terms of the conditional success formulas
depend only on the trials, independently of the particular regular
list that they survive.

A compatible nonregular enlargement on $v$ new vertices has
$O(m^{v-1})$ choices. The original list is regular, so at least one
relation $f(x)=y$ in the enlarged vertex set involves a new point,
and $f$ is injective. If both points are new, one label determines the
other. If only one is new, it is determined by the old point. There
are boundedly many choices of the positions of this relation for any
fixed factorial order and fixed $h,k$. No enlargement with $v=0$ is
possible, since the original arrows already determine all predecessors
and colors on the old set. Each candidate has ordinary conditional
probability $O(m^{-v})$, because the $v$ new targets mean exactly $v$
additional arrows. Its second ratio above is $O(1)$ by the arbitrary
finite prescription upper bounds, even for a pair of required
successes. This controls the normalization by the small success
probabilities. Thus the nonregular enlargements contribute $o(1)$ to
each fixed factorial moment under all three measures.

Exactly as for the union of missed cycles, the factorial moments of
order $q$ of the additional count are therefore $B^q+o(1)$, where in
the three cases respectively
\[
 B=\Lambda_k,\qquad
 B=\Lambda_k-M_i,\qquad
 B=\Lambda_k-M_i-M_{i'}+M_{ii'}.
\]
These are the leading means after excluding patterns matched by any
required successful trial. For the pair, a pattern matched by both was
subtracted twice and must be added back once. Bonferroni gives
$\PP_Y(C_\omega)=e^{-B}+o(1)$. Under $Y=1$ this and the slot count
give \eqref{eq:exact-list}. For the other two choices,
\[
 \E[Y\mid C_\omega]=
 \E[Y\mid B_\omega]\,\frac{\PP_Y(C_\omega)}{\PP_1(C_\omega)}.
\]
Inserting \eqref{eq:single-on-list}--\eqref{eq:pair-on-list} proves
\eqref{eq:conditional-one}--\eqref{eq:conditional-two}. At this step
$k$ is fixed. All positive exponential factors and their reciprocals
are bounded in terms of $k,\delta$. In particular, division retains
the uniform relative errors.

\paragraph{Concluding the second moment argument.}
Every trial fixing all vertices in $\omega$ survives, because each
observed cycle contains a switched step. Thus at least
$\eta_h|\mathcal T|$ trials survive for fixed $h$ (use $\eta_0=1$).
Under the weaker condition on $h$-tuples, the exceptional lists have
total probability $o(1)$ by \eqref{eq:exact-list}. Let
$X=\sum_i X_i$. On a nonexceptional regular observation,
$\E[X\mid C_\omega]\ge \eta_h |\mathcal T|/m$ for large $n$,
which tends to infinity. By \eqref{eq:conditional-one} and
\eqref{eq:conditional-two} each distinct surviving pair contributes
at most the product of its conditional means times
\[
 (1+o(1))\exp\!\left(\sum_{j>k}
                   \frac{(1-2\delta)^j}{j}\right),
\]
since the log of the excess factor is
$M_{ii'}^\infty-M_{ii'}$ and $c+u=1-a-a'\le1-2\delta$.
Diagonal terms in the conditional second moment sum to the conditional
mean, negligible compared with its square. Summing the uniform bounds
therefore gives, for bounded $h$,
\[
 \PP(X>0\mid C_\omega)
 \ge \frac{\E[X\mid C_\omega]^2}{\E[X^2\mid C_\omega]}
 \ge \exp\!\left(-\sum_{j>k}\frac{(1-2\delta)^j}{j}\right)-o(1),
\]
where the first inequality applies Cauchy--Schwarz to $X\mathbf 1_{X>0}$.
We have summed estimates weighted by the individual means, without
any union bound over pairs of trials.
For each fixed $k$ and $H_0$, the relative errors in \eqref{eq:exact-list}--\eqref{eq:conditional-two} are uniform across every regular list $\omega$ of size $h \le H_0$ and every surviving trial pair $(i,i')$ along the given deterministic regular profile sequence, because $B \le \Lambda_k$ is uniformly bounded and $e^{-B} \ge e^{-\Lambda_k} > 0$. Neither $Q$, $\mathcal T$, nor the event $\{X>0\}$ depends on $H_0$ or $k$. Taking $\liminf_{n\to\infty}$ first, then letting $H_0\to\infty$ (using tightness of the number of observed vertices and the $o(1)$ probability of nonregular or exceptional lists), and finally letting $k\to\infty$ sends the lower bound to one, proving \eqref{eq:joining-conclusion}.

\section{Completing a tour in the required window}
\label{sec:finish}
Choose the main scale $R=10^{25}L$. This lies in $[L,L^4]$ eventually. Apply the two packing results to a fresh exponential matrix with the prescribed row set $U\cup V$. The set has size at most $\sqrt n/L^{1.1}$. The support $W$ in the main construction is a union of $O(R)$ tree paths of total length $O(RH)=O(\sqrt{nL})$, so the auxiliary assertion applies for a sufficiently large fixed constant describing those paths. The failure probability for either required existence statement is at most $n^{-1000}$ for large $n$, by the numerical constants and the auxiliary error. We only require existence of a pair of graphs with the good properties and chosen chords. Probability of failure of existence is at most probability of failure of the sampled construction. Fix a witness using a deterministic ordering of the finite possibilities in the original column coordinates.

In (10) use for $J$ the indicator that this structure does not exist. The probability, on the budget events, of even one violating path endpoint is $o(1)$. In particular select the path to $Q_2$ described after (10), choosing its omitted arcs by least row. Its filled matrix has the two packings with high probability. The path and the packings can all be chosen before the last permutation of Section~\ref{sec:expose} is sampled. The witnesses need not be computed by the algorithm. Every deleted cell in the path is in a row of $U\cup V$, which these switches avoid. Their excesses relative to $Q_2$ therefore hold in the original matrix too.

Project to $D_2$ as in (8) and replace its law by the conditional uniform permutation at cost $o(1)$ in total variation. Right multiplication by any of these switches passes through the projection. Since every cycle meets $D_2$, finding a single cycle there suffices. We spell out the remaining step because the initial minimum length $s_1$ is too small for the main support to hit every cycle directly.

\sub{Raising the cutoff using auxiliary switches}
Suppose that on $N\sim n$ remaining points the current permutation
$\lambda$ is uniform conditional on all its cycles having length at least
$r\asymp \sqrt n/L^{1.23}$. It suffices for this law to hold within
$o(1)$ in total variation, since the following argument concerns one
success event. Fix the main packing at scale $R=10^{25}L$, including both
graphs and the union $W$ of their chosen paths and spines. Also fix
the disjoint auxiliary switches avoiding $W$ from the second packing.
These data are fixed before sampling $\lambda$. Thus $|W|\asymp\sqrt{nL}$,
the union $Y$ of the auxiliary common intervals has size
$\Theta(\sqrt n L^{1.31})$, and each auxiliary switch has
$O(\sqrt n\,\ell/L^{1.31})$ vertices.

Put $s_2=\lfloor\sqrt n/L^{0.3}\rfloor$. Reveal all cycles of $\lambda$
shorter than $s_2$, called medium cycles, and let $U'$ be their union.
With high probability there are $O(\ell)$ of them. Indeed let $p_j$ be
the probability that a uniform permutation on $j$ points has no cycle
shorter than $r$. We have $p_0=1$, $p_j=0$ for $0<j<r$, and
$j p_j=\sum_{i=0}^{j-r}p_i$ for $j\ge r$. Induction gives
$1/(2r)\le p_j\le1/r$ for $j\ge r$. For $d=\lceil C_0\ell\rceil$
the expected number of unordered $d$-tuples of distinct medium cycles
is bounded by
\[
             \frac{2}{d!}
             \left(\sum_{j=r}^{s_2-1}\frac1j\right)^d=o(1)
\]
for a sufficiently large constant $C_0$. In fact counting ordered
disjoint cycles of specified lengths gives the product of the reciprocal
lengths times $p_{N-u}/p_N\le2$, where $u\le d s_2=o(N)$ is their total
size. The sum inside parentheses is $O(\ell)$.

Conditional on these lengths, breaking ties randomly, their vertex
sets are uniform disjoint sets of the prescribed sizes. In particular
$|U'|=O(\ell s_2)$ on the good event and
$\E[|W\cap U'|\mid\text{lengths}]=O(\ell L^{0.2})=o(L)$.
Each medium cycle has expected intersection at least
$r|Y|/N=\Omega(L^{0.08})$ with $Y$ and misses it with probability
at most $\exp(-r|Y|/N)$. Moreover the conditional expected number
of pairs of distinct points of $U'$ lying in the same auxiliary
switch is at most
\[
 O\!\left(\left(\frac{\ell s_2}{n}\right)^2
           \frac{L^{2.62}}{\ell}
           \left(\frac{\sqrt n\,\ell}{L^{1.31}}\right)^2\right)
       =O(\ell^3 L^{-0.6})=o(1).
\]
Thus with high probability $|W\cap U'|=o(L)$ and we can choose one
auxiliary switch for each medium cycle, each meeting $U'$ in exactly
one point. Choose these using the revealed data alone. Their product
$\sigma$ has support $O(\sqrt n\,\ell^2/L^{1.31})$ and total excess
$O(\ell^2 L^{1.31}/n^{3/2})=o((L/n)^{3/2})$.

Remove every main reservoir whose portion of $W$ meets $U'$, hence
$o(L)$ reservoirs. Use the induced graphs on the survivors. The
mask construction still gives at least $n^2$ trials of each parity
for all sufficiently large $n$. To check this, use independent masks on
the surviving vertices. If $M$ was the original reservoir count,
a mask still has at least $M/3$ vertices except with probability
$e^{-\Omega(M)}$, and the same rectangle property with
$b=\lfloor M/100\rfloor$ holds. Thus the same depth-first search
and the same private-set and avoidance bounds apply.
Indeed at least $0.99M$ vertices remain eventually, so the mean
mask size is at least $0.495M$ and the lower-tail probability at
$M/3$ is at most $e^{-M/100}$. The private-set bound still uses
only the lower bound $M/4$ on cycle size. In particular
$\log T\ge10^{-6}M\ge10^{-19}R=10^6L$.
The sign of a length-$d$ switch is $(-1)^{d-1}$, so both signs are
available before revealing the final type. Let $W'$ consist
of the surviving spines and the chosen paths into them from the retained
arcs. Then $W'\subset W\setminus U'$, $|W'|\asymp\sqrt{nL}$, and the
support, injection and avoidance conditions for joining hold on $W'$.

Write $V'$ for the complement of $U'$ in the remaining $N$ points.
Since each medium cycle has an outgoing step under $\lambda\sigma$
and no other modified vertex in $U'$, no cycle of $\lambda\sigma$
is contained in $U'$. Conditional on the exposed data the restriction
$\lambda_2=\lambda|_{V'}$ is uniform with minimum cycle length at
least $s_2$. Extend the exposed cycles by the identity on $V'$ to
obtain $\lambda_0$. The projection of $\lambda\sigma$ to $V'$ is
\[
                    \lambda_2\gamma,\qquad
                    \gamma=(\lambda_0\sigma)[V'] .
\]
Indeed the final step back into $V'$ applies the additional map $\lambda_2$.
Every point of $V'$ fixed by $\sigma$ is fixed by $\gamma$. By the
transposition comparison (3), the conditional total variation
cost of replacing $\lambda_2\gamma$ by $\lambda_2$ is therefore at most
\[
             \frac{2s_2|\operatorname{supp}\sigma|}{|V'|-1}
                        =O(\ell^2 L^{-1.61})=o(1).
\]
Finally $s_2|W'|/|V'|=\Theta(L^{0.2})\to\infty$. The projection and
joining lemmas now apply to $W'$, using the parity appropriate to its
projected cycle type. With high probability one main trial completes
a tour. Its support is disjoint from every selected auxiliary switch,
so their excesses add. This gives combined excess at most
$R a+o((L/n)^{3/2})$, where $a$ is the main chord bound.

With our constants, $H\ge \frac12\,10^{-3}\sqrt{n/R}$ eventually, so
\[
        R a \le 2\cdot10^{42} R^{3/2}/n^{3/2}
                  \le 10^{80}(L/n)^{3/2}.
\]
By the choice of $T_*$ the auxiliary cost is absorbed too. Returning through the projections and the three chained total-variation comparisons via (3) (from Section~\ref{sec:expose} on $D$, Section~\ref{start:integral} on $D_2$, and the medium-cycle elimination above on $V'$) proves (1) with high probability in the actual full exponential model. In each comparison exceptional deleted cycles were ruled out by events measurable before sampling the remaining permutation. No probability of joining was union-bounded over the search tree.

\section{Running time and the uniform input law}\label{start:cost}
We count extractions in the uncapped searches of Section~\ref{start:exact} with the same tie rules. We then check the cap on the event that gives this count.

By (2) and $\max_{x>0} x\log(b/x^{3/2})=3b^{2/3}/(2e)$, we have, for sufficiently large $n$,
\[
 \E[\mathbf1_G N_B(T_*)]\le
  1+10n^2\exp\!\left(\frac{3}{2e}(256\cdot10^{81})^{2/3}L\right)
           \le n^{10^{56}} .
\]
Return to the ideal experiment with the two batches fixed. In (10) take $J(B)=1+\mathbf1_{G(B)}N_B(T_*)$. All the requisite $G(B_F)$ hold simultaneously with high probability by the elementary density-ratio bound. Markov's inequality, averaging over lists and allowing all previous exceptional probabilities, gives with high probability a total charge at most $n^{10^{57}}$. The conclusion transfers through the first projection comparison as before.

The first search extracts nodes of cost at most $A_1$. The second extracts nodes of cost at most $Z$. Thus (1) puts all their ordinary paths under the bound of (10). At a node entering ranked mode the minimum is at least $A_2$ because it satisfies every clause. Every assignment of its subproblem through $Z$, even one violating a skipped clause, is within $T_*$ of its minimum. Such an assignment is counted in the filled matrix since it avoids the forbidden cells. Ranked children partition the remaining assignments, so the charge bounds all extractions, counting overlaps between distinct ranked roots.

\paragraph{The cap on the good event.}
Let $q$ count all extractions in both uncapped searches. Each extraction creates at most $n$ children. Entry into ranked mode at the same node needs no new insertion. Counting both roots and all children, even those never extracted, gives on the event just proved
\[
       \#\text{insertions}\le 2+nq\le 2+n^{10^{57}+1}
                                < I_{\max}\qquad(n\ge2).
\]
The first refused insertion would also occur in the uncapped execution, contradicting this bound. Thus the algorithm never uses the fallback on this event. Even linear queue scans, dense assignment solves and copying all restrictions cost $O(n^6(1+q)^2)$ in total (Section~\ref{sec:costs}). This is at most $n^{10^{58}}$ for all sufficiently large $n$ on the event.

\paragraph{Censoring.}
Replace every entry above $\tau=L^5/n$ by a single symbol. For the one-cell exponential and uniform laws the squared distance between square roots of densities, including the atom, is
\[
       \int_0^\tau (1-e^{-x/2})^2\,dx+
       (\sqrt{1-\tau}-e^{-\tau/2})^2=O(\tau^3).
\]
The continuous term is bounded by $\int_0^\tau x^2/4\,dx$
and the atomic term is $O(\tau^4)$ since the two functions have
identical value and derivative at zero and bounded second derivatives
near zero. For densities $p,q$ with respect to Lebesgue measure plus
the point mass, write $I=\int\sqrt{pq}$. The squared distance is
$2(1-I)$. Integrating a product multiplies affinities, hence the full
squared distance is $2(1-I^{n^2})\le2n^2(1-I)$.
Applying Cauchy--Schwarz to
$|\sqrt p-\sqrt q|(\sqrt p+\sqrt q)$ for the product densities and
using $\|\sqrt p+\sqrt q\|_2\le2$ gives total variation
$O(\sqrt{n^2\tau^3})=o(1)$.

Here is a sufficient event measurable on the censored data. Require the cheap graph property in Section~\ref{sec:prob}, distinct costs for the visible assignments, a visible assignment minimum and a visible tour minimum within $\tau/2$ of it, and the extraction bound just proved when considering only visible assignments. A visible assignment uses solely uncensored cells. With the cheap graph property, an assignment using a hidden entry can be improved by more than $\tau/2$ since $\tau-(2L+2)p>\tau/2$, via the cheap cycle through it in the unrestricted graph. Thus in \emph{every} completion with the same censored data all assignments through the visible tour minimum are visible and the unrestricted minimum is unchanged. This also shows that the event holds with high probability in the exponential model, since $A_2-A=O(L^3/n)$ by the simultaneous deletion bound and (1) gives $Z-A<\tau/2$ eventually.

For precision concerning ties between queue nodes, use insertion order. Generate ordinary children in cycle order starting at the least vertex, and ranked children in increasing row order. Distinct assignments through the tour threshold have distinct costs, so tied low keys refer to the same assignment. Nodes with larger keys cannot affect the relative insertion order of any two surviving low keys. By induction on extractions the uncapped searches in every completion extract the same low-key sequence as the visible-only searches. The numbers of high-key insertions can differ, but $2+nq$ bounds all insertions in every completion. Hence the cap and time bounds hold for full uniforms.

Finally condition on the pattern of off-diagonal uniforms above $1/2$ and the values of the lower entries. Unless some row has no high entry, the synthesized diagonal is conditionally a vector of independent uniforms. Since $\tau<1/2$ eventually, the censored off-diagonal data are known in this conditioning. The censored completed law is within $n2^{-(n-1)}$ in total variation of the full uniform law. This proves the theorem for exactly the requested $n(n-1)$ input costs. \hfill$\square$

\section{Why the one-round search can be superpolynomial}\label{sec:one}

Consider the uncapped variant of Section~\ref{start:exact}, without the fallback. Take just the cycles of
$M_0$ shorter than a deterministic integer $1\le s\le n$, in the same order. Run
one ordinary search with this list and start the ranked continuation at
each node satisfying the list. Let $X_s$ count ranked extractions through the
first tour, counting the node that starts each ranked continuation. This search may generate branches lazily in the sense that it
never builds the Cartesian product of witnesses in advance.

\paragraph{One-round lower bound.}
Under the uniform input law of the theorem, put $b=\sqrt n/L^{3/2}$.
\begin{enumerate}
\item If $s=o(b)$, then $X_s=n^{\omega(1)}$ with probability tending
to one. This covers both $s_0$ here and
$\max(2,\lfloor\sqrt n/(L^2\ell)\rfloor)$ in the comparison in Section~\ref{sec:costs}.
\item If $s=O(b)$, then for every fixed $k>0$,
$\liminf_{n\to\infty}\PP(X_s>n^k)>0$.
Thus even at this boundary no fixed polynomial gives a high-probability
time bound for this search.
\end{enumerate}
These statements leave larger cutoffs open. They concern this branching
and ranking rule, without a claim about all possible one-round methods.

\subsection{Controlling the selected ordinary node}
Work first with the full exponential matrix and the independent
permutation $\pi$ of Section~\ref{sec:expose}. Let $W$ be the union of the recorded
cycles, and let $P_s$ be the cheapest assignment satisfying all recorded
clauses, of cost $A_s$. Reveal the full multiset of cycle lengths and
the actual cycles below $s$. Conditional on these data the unlabelled
matrix and fillers still have their original product law. Every
recorded clause refers to $M_0$. In particular $P_s$ is known from
the unlabelled matrix and the exposed row sets alone.

For clarity, the reverse estimate (10), with charge $n^{300}$,
applies to ordinary paths of this search through cost $A_s$.
To see this, divide the list for the analysis at $s_0$, using
lengths below $\min(s,s_0)$ first and $[s_0,s)$ second, the latter
possibly empty. The first counts can only decrease by truncation,
including the cumulative weights. Their factorial moment calculation
also holds with each class intersected with the truncation. The second
count has mean at most $12\log L+O(1)$ by summing reciprocals of
lengths, and variance at most its mean by counting disjoint pairs.
So with high probability it is at most $100\ell$, the total count
is at most $5L$, the first union has size at most $\ell s_0$, and
$|W|\le\ell s_0+100\ell s\le\sqrt n/L^{1.1}$.
Conditional on lengths alone, exposure within a class in random order
still gives a uniform next set on unused rows. When that clause is
violated, each of its rows currently uses its $M_0$ cell. The very
same minimum-deletion estimate (7) therefore bounds the increment,
also in the second group. The class budgets (6) and path budget (9)
follow with $A_s$ in place of $A_2$ and the first group's constrained
minimum in place of $A_1$. There is no terminal excess to pay.
After fixing the actual ordered sets, the reverse counting and
integration use only these budgets, the row unions and the elementary
bounds. In particular they do not require different reference
assignments for the two groups. This proves the stated application
of (10), with its good-event indicator on the left. The good events
have joint probability $1-o(1)$ before fixing the sets.

Follow a path to $P_s$ by deleting, at each violated clause, its
first cell omitted by $P_s$. All keys on the path are at most $A_s$,
and the first satisfying node has optimizer $P_s$ by uniqueness.
This path can be specified without the unexposed labels. On a fresh
matrix the chance that some removed-row tree has diameter above
$2z$, $z=\lceil1000\sqrt{nL}\rceil$, is at most
\[
             n e^{-\Omega(n)}+2n^3 e^{-625 L}
\]
by the single-path estimate and union over rows. Multiplication by
$n^{300}$ still gives $o(1)$. Apply (10) to the indicator of this
failure. With high probability every parent on the path has all the
diameter bounds in its filled matrix. Rerooting for each next deletion,
and using that the fillers implement the prohibitions, now gives
\[
 D_s=\{i:P_s(i)\ne M_0(i)\},\qquad
 |D_s|\le 5L(1+2z)\le 11000\sqrt n L^{3/2}.
\]

For an integer $L\le R\le L^4$ with $R\ge 10^{26}L$, apply (10)
also to failure of the single-switch conclusion of Section~\ref{sec:reservoir} with
forbidden rows $W$. The fresh failure bound there, with
$c=10^{-21}$, remains $o(1)$ after multiplication by $n^{300}$
since $cR\ge10^5L$. This applies for each deterministic choice of
$R$ used below. At the specified endpoint we obtain at least
$\exp(cR)$ distinct alternatives by using a family of one parity.
Each has excess at most
\[
        Ra\le C_* (R/n)^{3/2},\qquad C_*=2C/\varepsilon,
\]
where $a=C/(nH)$ and $H=\lfloor\varepsilon\sqrt{n/R}\rfloor$
as in the packing construction. All alternatives agree with $P_s$
on $W$. Thus they satisfy all clauses and avoid every deletion of
this path. Their costs are the same in the original and filled
matrices. The two uses of (10) above control the selection of
the endpoint without conditioning a fresh matrix on being selected.

\subsection{A cycle retained throughout a cost window}
Let $t>0$ be deterministic. Write $B_t$ for the rows where at least
one assignment satisfying the clauses through cost $A_s+t$ differs
from $P_s$. Given the exposed cycle data,
\[
                           \E |B_t|\le 2n^2t .
\]
Indeed fix the other cells and vary $x=C_{ij}$. The unrestricted
optimum is constant on each of at most two intervals, since the
best costs using and avoiding that cell have the forms $x+d$ and
$e$. Thus on each interval the recorded constraints are fixed.
There the best satisfying costs using and avoiding the cell again
have the forms $x+d'$ and $e'$. If $P_s$ avoids it and a competitor
in the window uses it, $0\le x+d'-e'\le t$, an interval of length
at most $t$. Empty classes do not contribute. The density is at
most one. Sum over the competitor's possible new cells to obtain
the bound.

Choose a cycle of a specified available length $j\ge s$ uniformly
among those of that length, with the length chosen using only the
multiset of lengths. Conditional on the exposed data, the matrix
and fillers, its row set is uniform on the $j$-subsets outside $W$,
by permutation symmetry. Both $D_s$ and $B_t$ are already determined.
If this cycle misses $D_s\cup B_t$, its original arrows remain in
every satisfying assignment through $A_s+t$. For $j<n$ this implies
$Z>A_s+t$ since every tour satisfies the clauses.

Whenever $Z>A_s+t$ and $C_*(R/n)^{3/2}\le t$, the displayed
alternatives force at least $\exp(cR)$ extractions. Indeed all
ordinary ancestors on the specified path have keys strictly below
$Z$ and must be processed. In its ranked continuation each alternative
remains in some descendant until extracted, by the partition rule.
That descendant's key is at most the alternative's cost, also strictly
below $Z$. Overlaps with other ordinary branches cannot remove this
work inside the specified subtree.

\subsection{The two ranges of cutoffs}
For $s=o(b)$ set
\[
 f=\min(L,b/s),\qquad R=\lceil L f^{1/8}\rceil,\qquad
 t=f^{1/4}(L/n)^{3/2}.
\]
Here $f\to\infty$, so eventually $10^{26}L\le R\le L^4$ and
$C_*(R/n)^{3/2}<t$ because $3/16<1/4$.
Markov's inequality gives $|B_t|\le\sqrt n L^{3/2}f^{1/2}$
with probability $1-o(1)$. The number of cycles of lengths in
$[s,s f^{1/4}]$ has mean $\frac14\log f+O(1)$ and variance at
most its mean. Indeed each length $j$ contributes mean $1/j$,
and each ordered pair of distinct cycles of lengths $j,h$
contributes in expectation $1/(jh)$ if $j+h\le n$ and zero
otherwise, by disjoint cycle counting. Hence such a cycle exists
with high probability. Use the least available length in the interval.
On the size events the conditional probability of intersecting
$D_s\cup B_t$ is at most
\[
       \frac{s f^{1/4}(|D_s|+|B_t|)}{n-|W|}
                    =O(f^{-1/4})
\]
since $s\le b/f$. This proves the first claim in the exponential
model, with an explicit lower bound $\exp(cL f^{1/8})$.

For $s\le M b$ with fixed $M>0$ and fixed $k>0$, take
\[
 r=10^{26}(k+1),\quad R=\lceil r L\rceil,\quad
 T=2C_*(2r)^{3/2},\quad t=T(L/n)^{3/2}.
\]
Eventually $R\le L^4$, the switch cost is below $t$, and
$\exp(cR)>n^k$. The chance of $|B_t|>40T\sqrt n L^{3/2}$
is at most $1/20$. The count $Y$ of cycles with lengths in
$[s,2s]$ has mean $\mu\ge\log 2$ and variance at most $\mu$.
Thus $\PP(Y>0)\ge\mu^2/\E Y^2\ge\mu/(1+\mu)>0.4$ by
Cauchy--Schwarz. With probability at least $0.3$ eventually, the
interval is occupied and all required bounds hold. These tests
precede the choice of the residual cycle's row set. Take the least
available length $j$ there. Put $m=|(D_s\cup B_t)\setminus W|$
and $N=n-|W|$. The conditional avoidance probability is
\[
 \prod_{i=0}^{j-1}\left(1-\frac{m}{N-i}\right)
 \ \ge\ \exp(-4jm/n)
 \ \ge\ \exp\bigl(-8M(11000+40T)\bigr),
\]
since $N-j\ge n/2$ and $m=o(n)$, using
$\log(1-x)\ge-2x$ for $0\le x\le1/2$. This gives the asserted
positive lower limit, which may depend on $k$ and $M$.

\paragraph{Transfer to the requested inputs.}
In both cases $A_s-A=O(L^3/n)$ by at most $5L$ witness deletions
and the cheap-cycle bound. Hence $A_s+t<A+\tau/2$ eventually on
the good events of Section~\ref{start:cost}. More precisely, use the following
visible event. Require the cheap graph property, distinct visible
assignment costs, visible minima $A,A_s$ with this inequality,
no visible tour through $A_s+t$, and at least $\exp(cR)$ visible
satisfying assignments through that threshold in the specified
ordinary endpoint's subtree. Compute the path using visible optima
alone. In every completion of those data an assignment containing
a hidden entry admits an unrestricted improvement exceeding $\tau/2$.
Thus the unrestricted optimum is visible, every assignment up to
the threshold is visible, and the path, whose keys are at most
$A_s$, is unchanged. The event follows from the exponential-model
bounds above, and it forces the same extraction lower bound in
every completion. The two censored-law comparisons of Section~\ref{start:cost}
change its probability by $o(1)$, proving both claims. \hfill$\square$
\section{Why the second round changes the bound}\label{sec:costs}
\subsection{The obstruction and the role of stability}
For the search in Section~\ref{sec:one}, the natural scale is
$b=\sqrt n/L^{3/2}$. At a fixed multiple of the terminal budget
$(L/n)^{3/2}$, the expected number of rows free to move in \emph{any}
competing assignment is $O(\sqrt n L^{3/2})$. One uniformly placed
residual cycle much shorter than $b$ is likely to miss every one of them.
Meanwhile Section~\ref{sec:reservoir} provides more than any prescribed polynomial number
of competitors if we allow a sufficiently large constant in the budget.
This explains both the order of the quantifiers and the positive lower
limit at the boundary in Section~\ref{sec:one}. It is an obstruction to enumerating
all assignments below the optimum once the cuts have stopped.

There is also a separate difficulty with the proof technique.
Suppose a single cutoff is $\sqrt n/L^\beta$ and one asks how to
preserve a random permutation after the deletions. With the uniform
diameter estimate the displacement bound is $O(\sqrt n L^2)$, so
the direct use of (3) gives a vanishing error for $\beta>2$.
Even the path-specific displacement estimate of Section~\ref{sec:one} gives
only $\beta>3/2$ by this test. Yet for an auxiliary support of order
$\sqrt n L^\zeta$, the hit estimate asks for $\zeta>\beta$ and the
cost of $O(\ell)$ requests is $O(\ell^2 L^\zeta/n^{3/2})$.
To absorb this using (2) we want $\zeta<3/2$. These requirements
are incompatible. This calculation describes sufficient estimates.
It does not prove failure of one round for $s/b\to\infty$.

The first batch uses $\beta=12$, leaving ample room for the first
comparison. The second batch costs so little that almost every first
decision on a short cycle is forced to stay put. More precisely, the
interval argument before (8) freezes all first rows on cycles below
$\sqrt n/L^{22}$. Thus the next comparison pays for $O(\ell)$ extra
prohibitions instead of $O(L)$. The error is $O(\ell L^{1-\beta})$.
We can now take
\[
            1<\beta=1.23<\zeta=1.31<1.5.
\]
The resulting auxiliary switches handle the cycles up to $s_2$.
For the remaining cycles the main support of order $\sqrt{nL}$
has expected intersection at least a constant times $L^{0.2}$.
The weighted type estimate in Section~\ref{sec:joining-families} makes the aggregate error
vanish. The second round works because both its \emph{cost} and its
\emph{displacement relative to the first optimum} are controlled.

\subsection{Which powers matter}
The logarithm of the list estimate (2) is $O(L+nt^{2/3})$,
so $t=O((L/n)^{3/2})$ suffices. A longer budget would be costly
\emph{in this estimate}. A matching necessity for arbitrary algorithms
does not follow. At scale $R$ the main construction pays $O((R/n)^{3/2})$
and gives $\exp(\Omega(R))$ trials. This explains $R$ of order $L$.
The overlap computation lets us use all those trials on one support.

For comparison, consider the one-round cutoff $\max(2,\lfloor\sqrt n/(L^2\ell)\rfloor)$. Suppose we budget one closing chord per switch, with switch count $K_o$ and maximum switch length $H_o$ given by
\[
 K_o=L^6\ell^{10},\qquad H_o=\left\lfloor\frac{\sqrt n}{L^4\ell^6}\right\rfloor.
\]
Then $K_oH_o\asymp\sqrt n L^2\ell^4$ and
$K_o H_o^2 L^2/n=O(\ell^{-2})$. Allowing $O(K_o/(nH_o))$ per preselected chord gives a total budget of
$O(L^{16}\ell^{26}/n^{3/2})$. Its contribution to the logarithm of the list bound is $O(L^{32/3}\ell^{52/3})$. Using many entry points and a sparse graph removes that loss.

Enumerating all witness tuples also has a cost.
There are $\Omega(\log n)$ original cycles of lengths between
$n^{1/8}$ and $n^{1/4}$ with high probability, by the reciprocal-length
sum and variance bound from Section~\ref{sec:prob}. Each contributes at least
$n^{1/8}$ choices, forcing $\exp(\Omega(L^2))$ initialization work
when every tuple is built. This assertion transfers using only visibility
of the unrestricted optimum as in Section~\ref{start:cost}. The reverse integral
eliminates that initialization expense.

\subsection{Where the numerical exponent comes from}
The following constants enter the analysis. The insertion cap uses the exponent for total search charge plus three.
Here $c$ is the common packing error and trial exponent, and $T_*$ is
measured in units of $(L/n)^{3/2}$.

\noindent{\small\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}r@{}}
\toprule
Analysis quantity & Explicit constant\\
\midrule
Power of $n$ in the reverse charge (10) & $300$\\
$\varepsilon$ and $c_1$ in Section~\ref{sec:reservoir} & $10^{-3},\, 10^{-3}$\\
$\delta$ and $c_2$ in Section~\ref{sec:reservoir} & $10^{-12},\, 10^{-18}$\\
$D$ and $c_3$ in Section~\ref{sec:reservoir} & $10^7,\, 10^{-5}$\\
$C$ and $c$ in Section~\ref{sec:reservoir} & $10^{39},\, 10^{-21}$\\
Main packing scale $R/L$ & $10^{25}$\\
Fresh-matrix failure bound & $n^{-1000}$\\
Tour-window coefficient in $T_*$ & $10^{81}$\\
Exponent for expected list size on $G$ & $10^{56}$\\
Exponent for total search charge & $10^{57}$\\
Running-time exponent $K$ & $10^{58}$\\
\bottomrule
\end{tabular*}}

Keeping $d'\le5L$ in the simplex volume gives the $n^{300}$ reverse charge (10).
In Section~\ref{sec:reservoir} the factor $c_1\varepsilon^2/48$ controls the proportion
of credited spines. This in turn permits the new $\delta$, hence
$M\ge10^{-13}R$ and $c_2 C/2=5\cdot10^{20}$.
The choice $cR=10^4 L$ pays for (10), with
$n^3 e^{-10^4 L}+e^{-n^{1/10}}<n^{-1000}$ eventually.
The auxiliary error also falls below every inverse power.
The leading coefficient for the main switch cost is at most
$(2C/\varepsilon)(R/L)^{3/2}=2\cdot10^{79.5}<10^{80}$.
The extra factor ten in the window absorbs the auxiliary cost.

For window coefficient $A_0$ the leading power from (2) is
$3(256A_0)^{2/3}/(2e\log 2)$, less than $4\cdot10^{55}$
at $A_0=10^{81}$. Thus the dominant numerical loss is the construction
of sufficiently many disjoint sets of paths and their cheap chords.
The gap between $10^{56}$ and $10^{57}$ pays for $n^{300}$,
a Markov bound and rounding. For $q$ extractions there are at most
$2+nq$ queue insertions over both searches, with $O(n^3)$ arithmetic
per child and $O(2+nq)$ comparisons per extraction. Even the bound $O(n^6(1+q)^2)$ gives the displayed exponent $K = 10^{58}$. None of these numerical constants is claimed to be close to optimal.

\section{Scope, limitations, and open problems}\label{sec:limits}

We record six limitations of Theorem~\ref{thm:main} and Theorem~\ref{thm:obstruction}:
\begin{enumerate}
\item \textbf{Expected time.} The exhaustive fallback rules out polynomial expected time for this algorithm. Section~\ref{sec:rare-cut} proves a lower bound. It does not restrict other exact algorithms.
\item \textbf{Non-practical exponent.} The constant $K = 10^{58}$ is a theoretical existence bound produced by multiplying conservative margins across the packing, window-count, and reverse-integral estimates (Section~\ref{sec:costs}). It gives no practical crossover and is not claimed to be tight.
\item \textbf{Cost distribution.} The probabilistic analysis applies strictly to $n(n-1)$ independent $U[0,1]$ nonloop arc costs (and, internally, i.i.d.\ $\Exp(1)$ costs). Extending the result to general continuous densities near zero, discrete distributions, or correlated/metric costs is open.
\item \textbf{Computation model.} Theorem~\ref{thm:main} uses exact arithmetic on the additive real RAM (additions, comparisons, and polynomial-magnitude integer bookkeeping). A finite-precision bit-RAM analysis with explicit polynomial bit-length guarantees is not proved here.
\item \textbf{Scope of the one-round obstruction.} Theorem~\ref{thm:obstruction} concerns only the uncapped search of Section~\ref{sec:one}. It gives no lower bound for $s/b\to\infty$ or for other branching rules.
\item \textbf{Analytic proof without formal mechanization.} The asymptotic theorems are proved analytically. The companion replay package (Section~\ref{sec:checks}) checks exactness on small integer-grid instances and verifies finite algebraic and combinatorial identities, including negative controls for invalid conditioning shortcuts. It does not prove the asymptotic probability bounds, and no machine-checked formalization (such as in Lean) exists yet.
\end{enumerate}

\subsection{A rare cut forces exhaustive search}\label{sec:rare-cut}

For some constant $C$ and all sufficiently large $n$, the expected number
of operations is at least $(n-1)!\exp(-C\log^3 n)$. Put $k=2L$, $m=n-k$,
$p=64\log(n)/m$ and $D=(2L+1)p$. Then $m>s_1$, $k/n^2<D<1/2$ and
$m2^{-k}<1/2$ eventually.

\paragraph{Repairing a partial matching.}
In an independent uniform $m\times m$ square call cells of cost at most
$p$ cheap. With probability $1-o(1)$ every set of $a\le m/4$ vertices
on either side has at least $2a$ cheap neighbors. Any two sets on
opposite sides, each larger than $m/4$, also share a cheap edge.
For the first failure choose the set and $2a$ possible neighbors.
For the second choose the two sets. The respective bounds are
\[
 2\sum_{1\le a\le m/4}m^{3a}e^{-pa(m-2a)}\le 2\sum_{a\ge1} n^{-29a},
 \qquad 4^m e^{-pm^2/16}.
\]
Direct cheap edges from rows to columns and matched edges in reverse.
From a free row, each pair of steps doubles the reached row count
while it is at most $m/4$, unless we reach a free column first.
Search backward from a free column in the same way. Each search takes
at most $L$ pairs of steps. If neither finds a free opposite endpoint,
a cheap edge joins the reached sets. Erase repeated-vertex segments.
No forward edge on the resulting path belongs to the matching, since
the next step would reverse it. Each augmentation adds at most $2L+1$
cheap edges and costs at most $D$. If $A$ is the assignment minimum,
every matching of size $m-h$ therefore costs at least $A-hD$.

\paragraph{The cut.}
Take the first $k$ cities in column order as $S$ and the rest as $T$.
Require nonloop costs inside $S$ below $n^{-2}$ and crossing costs above
$D$. Require an entry above $1/2$ among the first $k$ columns in every
$T$ row. The probability is
\[
 n^{-2k(k-1)}(1-D)^{2km}
 \left[1-\left(\frac{1/2-D}{1-D}\right)^k\right]^m
 \ge \exp(-O(\log^3 n)).
\]
Indeed the last factor is at least $1-m2^{-k}$, and $kmD=O(\log^3 n)$.
Given these requirements and the first qualifying index in each $T$ row,
the selected entries are independent uniform on $(1/2,1)$. Hence the
completed $T$ square has independent uniform entries. Require the two
graph properties there and a single cycle for its optimum. These cost
a further factor $(1-o(1))/m$. Column permutations preserve both properties
and act transitively on assignments, and the optimum is unique almost surely.

\paragraph{Counting extractions.}
A tour crosses $h\ge1$ times each way. Its $m-h$ internal $T$ arcs
cost at least $A-hD$. The tour thus costs more than $A+D$.
In contrast, any cycle on $S$ paired with the optimum on $T$ costs at
most $A+k/n^2<A+D$. No clause forbids the long $T$ cycle.
A proper subset of a simple cycle's arcs contains no cycle. Each batch
comes from one permutation, so it excludes at most one cycle on all of $S$.

Suppose no insertion is refused. Each surviving assignment starts in
the second root. Ordinary branching preserves a covering child.
Ranked branching preserves one unless it removes that very assignment
by extraction. The covering key stays below every tour cost.
Thus at least $(k-1)!-2$ assignments require extraction, each requiring
an insertion. The last $L$ factors of $(2L-1)!$ give at least $L^L$.
Since $L\log L/\log n\to\infty$, the required count eventually exceeds
$I_{\max}$. This contradiction forces refusal, possibly in the first
search. The traversal then visits all $(n-1)!$ tours. Multiplying by
the event probability proves the bound.

\section{Finite checks, replay package, and disclosure}\label{sec:checks}

No computed observation enters any asymptotic estimate in this paper. Alongside this manuscript, the companion directory \texttt{replay/} contains seven self-contained Python~3 standard-library check suites and a POSIX runner \texttt{sh replay.sh} that compares every suite's output against saved reference transcripts (verified with SHA-256 checksums in \texttt{replay/SHA256SUMS.txt}).

\paragraph{Summary of finite checks.}
Solver inputs use exact integer numerators over a common positive denominator, covering every binary off-diagonal matrix for $n \in \{2,3,4\}$ and $120$ seeded instances for $5 \le n \le 9$ (seed \texttt{20261218}). Test cutoff overrides exercise both clause batches at small sizes, while the default cutoffs implement Section~\ref{start:exact}. These checks exercise the queue searches without the cap. They do not test the depth-first fallback.

\noindent{\small\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}r@{}}
\toprule
Finite check suite & Verified cases or comparisons\\
\midrule
Two-round solver versus brute-force enumeration & 17,136 calls on 4,284 matrices\\
One-round baseline solver versus enumeration & 8,568 calls on 4,284 matrices\\
Exact cutoff arithmetic and phase checks & 107 sizes, 4,174 matrices\\
Nonempty second batch and both batches nonempty & 1,008 and 54 checks\\
Reverse-price substitution recovery & 1,413 entries on 1,046 paths\\
Unmarked hook formula and anchored conjugation & 434 and 210 cases\\
Projection identity checks & 647,773 triples\\
Rectangular tree rerootings and assignment encodings & 175 and 231,160\\
Private-interval full versus projected tour tests & 1,282,176 comparisons\\
Overlap category-word expansions & 87,376 words\\
\bottomrule
\end{tabular*}}

\paragraph{Negative controls for Section~\ref{sec:joining-families}.}
Let $Q$ be uniform on the nine-cycles on $\{0,\ldots,8\}$, with trials $(0\,1\,2\,3\,4)$ and $(0\,1\,2\,5\,6)$ and partial injection $f$ mapping $(0,1,3,4,5,7,8)$ to $(1,2,4,0,6,8,7)$. Observing colored cycles through length two and prescribing a switched loop at $7$ (so $Q(8)=7$), let $B$ denote occurrence of this list and $C$ denote exact occurrence with no additional observations. Exhaustive enumeration over all $8! = 40{,}320$ nine-cycles gives:
{\small\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Event & Total & Trial 1 succeeds & Trial 2 succeeds & Both succeed\\
\midrule
$B$ & 5,040 & 1,680 & 1,680 & 742\\
$C$ & 985 & 778 & 674 & 532\\
\bottomrule
\end{tabular}
\end{center}}
Under $B$, independent private-interval conjugation matches the exact count $742/5040$. Under $C$, applying the same randomization directly after imposing $C$ yields $56/197$ instead of the exact conditional joint probability $532/985$. This failure occurs across all five test configurations in \texttt{replay/auditcheck/}, demonstrating why Section~\ref{sec:joining-families} must evaluate moments on $B_\omega$ first and pass to $C_\omega$ via alternating binomial inversion. Likewise, across all $522$ regular prescribed lists in the exhaustive nine-cycle pass, omitting nonregular enlargements corrupts $30$ of the exact joint counts, confirming that nonregular terms must be bounded after normalization before passing to the limit.

\paragraph{Research-system disclosure.}
Ian D'Ambrosio is the sole author and accepts full responsibility for this work. The research system \textbf{Beyond}, operated by Nth Research Collective, provided material assistance in proof exploration, adversarial verification, manuscript drafting, and construction of the finite-check replay suite.

\end{document}